\documentclass[11pt,a4paper]{article}

\usepackage[margin=20.5mm,headheight=14pt,headsep=13pt,footskip=20pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array,multirow}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,shapes.geometric}
\usepackage[most]{tcolorbox}
\usepackage[colorlinks=true,allcolors=black,
  pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}]{hyperref}

\ifdefined
\else
  \AtBeginDocument{}
\fi

\definecolor{ink}{HTML}{000000}
\definecolor{charcoal}{HTML}{333333}
\definecolor{midgray}{HTML}{555555}
\definecolor{strokegray}{HTML}{666666}
\definecolor{rulegray}{HTML}{CCCCCC}
\definecolor{medtint}{HTML}{EBEBEB}
\definecolor{lighttint}{HTML}{F5F5F5}
\definecolor{paletint}{HTML}{FAFAFA}

\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{charcoal}}{\thesubsection}{0.6em}{}
\titlespacing*{\section}{0pt}{1.15em}{0.36em}
\titlespacing*{\subsection}{0pt}{0.80em}{0.24em}

\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height \headrulewidth\hfill}}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\small\color{midgray}\thepage}
  \renewcommand{\headrulewidth}{0pt}
}

\newtheoremstyle{editorial}
  {0.58em}{0.58em}{\itshape}{0pt}{\bfseries\color{ink}}{.}{0.5em}{}
\newtheoremstyle{editorialplain}
  {0.58em}{0.58em}{\normalfont}{0pt}{\bfseries\color{charcoal}}{.}{0.5em}{}

\theoremstyle{editorial}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{editorialplain}

\newtcolorbox{calloutbox}[2][]{
  enhanced,
  breakable,
  colback=lighttint,
  colframe=ink,
  boxrule=0pt,
  leftrule=2.5pt,
  arc=1.5pt,
  left=9pt,right=9pt,top=6.5pt,bottom=6.5pt,
  title={\textbf{\color{ink}#2}},
  coltitle=ink,
  attach title to upper={\par\vspace{2pt}},
  #1
}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Bfull}{B_{\mathrm{full}}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\codesm}[1]{\texttt{\scriptsize #1}}
\newcommand{\ord}{\operatorname{ord}}

\begin{document}

\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} A View from Infinity:\\[0.16em]
  Concrete List Decoding for Reed-Solomon Codes\\[0.16em]
  Beyond Order Two\par}
  \vspace{0.85em}
  {\large Jonas Hertner\par}
  \vspace{0.15em}
  {\small\color{charcoal} Independent Researcher\par}
  \vspace{0.10em}
  {\small\color{midgray} \texttt{jonashertner@pm.me}\par}
  \vspace{0.25em}
  {\small\color{midgray} 23~December~2026\par}
\end{center}
\vspace{0.45em}

\begin{calloutbox}[colback=lighttint,colframe=ink]{Abstract}
\small
Modern hash-based STARKs rely on concrete list-decoding bounds for rate-$1/2$ Reed-Solomon codes well past the Johnson radius. On the KoalaBear benchmark ($p = 2{,}130{,}706{,}433$, extension field $\F_{p^6}$, block length $N = 2^{18}$), order-one methods stop at $68.55$~bits and merged Lean~4 order-two bounds top out at $70.62$~bits, while finite-anchor capacity decoders overshoot the $70.65$-bit candidate budget $\Bfull \approx 2.70 \times 10^{17}$ by $18$ to $34$ orders of magnitude. Shifting the vantage point from finite sites to $X = \infty$ and to an indeterminate moving point~$X$ removes this denominator blowup. A machine-checked Lean~4 perimeter ($704$ modules) seals every regime outside irreducible order-three equations of degree $5 \le b \le 30$. Exact-integer proofs (\code{EXACT\_DIFF\_ZERO}) then eliminate every positive-dimensional polynomial family through $b = 30$, close all degrees $5 \le b \le 30$ unconditionally through height $764$ at $70.65$~bits and across all $3{,}649$ heights at $67.94$~bits, seal all degrees through nine and $52$ of $55$ decic patterns (all decics through height $3{,}023$), and close high-degree affine separants unconditionally without multiplicity assumptions.\par\vspace{0.45em}
Five exact sharpness and impossibility barriers separate viable arguments from dead ends on the remaining isolated-point frontier: explicit irreducible equations carrying up to $2.46 \times 10^{15}$ ($\Theta(k^3)$) isolated solutions that refute received-word-free function-field rigidity, Order-$4$ global saturation and local $t$-adic syzygy collapse, unique optimality of the first-layer separant paired with high-order $\eta$-leading attainability and negative nonlinear schedule surpluses, sharp nonlinear clearing and raw weight-cone walls, and a balanced-margin convexity barrier. Together these results reduce the remaining gap to how multiple distinct list members correlate against a single received word. All Lean~4 modules, proofs, and zero-float replay scripts are publicly archived.
\end{calloutbox}

\section{Why Concrete List Decoding Stalls}
\label{sec:intro}

Fast cryptographic proofs pay for every missing bit of soundness. In interactive Reed-Solomon proximity tests such as FRI and its successors, shortening a proof means lowering the agreement threshold~$A$ required of an accepted codeword while proving that the list of nearby polynomials stays below a strict security allowance. At exact rate~$1/2$, the classical Johnson bound guarantees small lists only down to agreement ratio $1/\sqrt{2} \approx 0.7071$, buying $64.00$~bits of soundness over $128$ queries (dropping to $61.33$~bits at maximal height overhead). Every bit past the Johnson wall requires algebraic differential equations that encode agreement with a received word across Hasse derivatives of order one, two, or three.

On the KoalaBear interactive Reed-Solomon benchmark, those numbers are concrete and unforgiving. The base prime is $p = 2{,}130{,}706{,}433$ (with $p \equiv 2 \pmod{3}$ and $(p - 1)/2^{18} = 8{,}128$), coefficients live in the degree-six extension $L = \F_{p^6}$ ($\log_2 |L| \approx 185.93$), the evaluation domain consists of $N = 2^{18} = 262{,}144$ prime-field sites, and the target code has dimension $K = 2^{17} = 131{,}072$. After standard proximity-gap reductions, the core list-decoding task asks how many distinct polynomials $f \in L[X]$ of degree at most $k = 131{,}071 + h$ (across height overhead $201 \le h \le 3{,}849$, so $k \le 134{,}920$) can agree with an arbitrary received word~$w$ on at least~$A$ sites. At $70.65$~bits of soundness, $A = 178{,}808$ (with $128 \cdot (-\log_2(A/N)) \approx 70.6494$ and $3A - N - 2k \ge 4{,}440$); sensitivity checks run through five scores down to $71.00$~bits ($A = 178{,}469$).

Throughout this paper, we report in-budget candidate bounds directly in scientific notation on the common scale $\mathbf{10^{15}}$ (making direct comparison against the allowance immediate, while reporting every exact integer in Appendix~\ref{app:repro}). At $70.65$~bits, the exact candidate allowance is
\begin{equation}
  \label{eq:budget}
  \Bfull \;=\; 269{,}648{,}998{,}068{,}151{,}729 \;\approx\; 269.65 \times 10^{15} \;=\; 2.70 \times 10^{17}.
\end{equation}
All sensitivity checks hold $\Bfull$ fixed so margins remain directly comparable across scores.

\paragraph{The concrete wall beyond order two.}
Recent breakthroughs have transformed asymptotic list decoding while leaving this concrete regime wide open. First, a wave of proximity-gap counterexamples~\cite{CS25,DG25,KKH26,Kambire26,DKTZ26,KTZ26} proved that general linear codes cannot surpass $1.5$ times the Johnson gap and that Reed-Solomon proximity gaps fail near capacity over both binary and prime fields. Crossing $70.65$~bits therefore demands Reed-Solomon differential algebra rather than generic coding bounds. Second, first-order hidden-derivative methods~\cite{DKT26,Gab26,ArkLib26} hit an exact rate-$1/2$ ceiling of $(1 + \sqrt{6})/5 \approx 0.6899$, stopping at $68.55$~bits ($A \ge 180{,}853$). Third, formal order-two analysis on KoalaBear tops out at $70.62$~bits in the merged Proximity Prize benchmark~\cite{ProximityPrizePR882}, because the order-two interpolation box runs out of free monomials past that agreement ratio.

One might hope that the 2026 polynomial-time capacity breakthroughs~\cite{Jer26,BCPZZ26,HKS26,YZ26} would settle $70.65$~bits at once. They do not. Table~\ref{tab:lit} audits each approach against KoalaBear's exact parameters. The finite-anchor Hasse-Taylor lifting theorems of Jeronimo~\cite{Jer26} and Harsha, Kumar, and Saptharishi~\cite{HKS26} apply to arbitrary words and prime-field domains, yet expanding around a finite site divides recursively by powers of the separant $R_W$. Even on a single chart before summing over anchors, the resulting Bezout degree hits $2.56 \times 10^{52}$ in~\cite{Jer26} and $1.30 \times 10^{36}$ in~\cite{HKS26}, exceeding $\Bfull$ by $34$ and $18$ orders of magnitude. Kopparty-style root finding in~\cite{BCPZZ26} incurs a factor $q^{4r+6}$ that is vacuous for $q = p^6 \approx 2^{186}$, while Yuan and Zhu~\cite{YZ26} require block lengths above $e^{10^4}$ and multi-coset domains over $\F_p$ rather than a single subgroup over $\F_{p^6}$.

\begin{table}[t]
\centering
\caption{Concrete audit of 2026 Reed-Solomon list-decoding bounds on the KoalaBear $70.65$-bit benchmark ($N = 2^{18}$, $k_{\max} = 134{,}920$, $A = 178{,}808$, target budget $\Bfull \approx 269.65 \times 10^{15}$).}
\label{tab:lit}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.0cm}crrY@{}}
\toprule
\textbf{Method / Source} & \textbf{Order} & \textbf{Soundness} & \textbf{Scale} & \textbf{Status on KoalaBear $70.65$} \\
\midrule
Classical Johnson & $0$ & $64.00$~b & $O(N)$ & Stops $30{,}500+$ hits above $A$ ($61.33$~b at $k_{\max}$). \\
Dao, Kominers, Thaler~\cite{DKT26};\newline Gabizon~\cite{Gab26} & $1$ & $68.55$~b & $O(N)$ & Exact $d = 1$ cap ($A \ge 180{,}853$). \\
Proximity Prize PR~\#882~\cite{ProximityPrizePR882} & $2$ & $70.62$~b & $< 2.75 \times 10^{17}$ & Merged Lean~4 order-$2$ ceiling. \\
Brakensiek et al.~\cite{BCPZZ26} & $3$ & Capacity & $q^{18} \approx 2^{3347}$ & Vacuous for $q = p^6 \approx 2^{186}$. \\
Jeronimo~\cite{Jer26} & $3$ & Capacity & $2.56 \times 10^{52}$ & $9.49 \times 10^{34}\times$ over $\Bfull$ (single chart). \\
Harsha, Kumar, Saptharishi~\cite{HKS26} & $3$ & Capacity & $1.30 \times 10^{36}$ & $4.83 \times 10^{18}\times$ over $\Bfull$ (single chart). \\
Yuan, Zhu~\cite{YZ26} & $\gg 1$ & Capacity & $O(1)$ asymp. & Needs $b > e^{10^4}$, multi-coset, $\F_p$. \\
\textbf{This work (infinity + moving eval.\ + separant)} & $\mathbf{3}$ & $\mathbf{70.65\text{ to }71.00}$ & $\mathbf{\le 2.69 \times 10^{17}}$ & \textbf{Lean~4 outside $5 \le b \le 30$; all $5 \le b \le 30$ closed for $h \le 764$ ($70.65$~b) and full height at $67.94$~b; all $b \le 9$, all $u \ge 2$ at $b = 10$, unrestr.\ $b = 10$ ($h \le 3{,}023$, $52/55$ $EW$), affine sep.\ ($10.57 \times 10^{15}$), and all pos.-dim.\ families closed.} \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{The order-three algebraic differential equation.}
To cross $70.62$~bits, we interpolate an irreducible polynomial in four formal Hasse jet slots $(Y, Z, E, W)$ representing $(f, f^{[1]}, f^{[2]}, f^{[3]})$, where the $j$-th Hasse derivative sends $X^i$ to $\binom{i}{j} X^{i-j}$ for $i \ge j$ and zero otherwise. Every candidate polynomial $f$ of degree at most~$k$ satisfies the static identity
\begin{equation}
  \label{eq:ode}
  R\big(X,\, f,\, f^{[1]},\, f^{[2]},\, f^{[3]}\big) \;=\; 0.
\end{equation}
After stripping $X$-content, $R$ is primitive and irreducible over $L(X)$, and its monomials obey four jet caps: exact total jet degree $b$ (weights $(1,1,1,1)$), derivative weight $r$ (weights $(0,1,2,3)$), upper weight $c$ (weights $(0,0,1,2)$), and exact $W$-degree $u$ (weights $(0,0,0,1)$), plus the true-weight cap assigning $X$ weight~$1$ and slot~$j$ weight $k - j$, bounded by $bk$. Our machine-checked Lean~4 stack seals everything outside the compact wedge
\[
  5 \le b \le 30,\qquad 4 \le r \le 12,\qquad 2 \le c \le 6,\qquad 1 \le u \le 3,
\]
subject to $2u \le c$ and $2c - u \le r \le b + c$, across height overheads $201 \le h \le 3{,}849$. We write $H$ for maximum horizontal degree $z + e + j$, $g$ for maximum $e + j$, and $H_i$ for maximum horizontal degree on the homogeneous jet layer of degree $b - i$.

\paragraph{Honest epistemic accounting.}
In concrete list decoding, mixing machine-checked proofs with conditional bounds breeds confusion. Throughout this paper, we keep three tiers strictly separate (Table~\ref{tab:ledger}). \textbf{Tier~I} consists of theorems compiled in Lean~4 and verified by \code{leanchecker} under standard axioms only ($704$ distinct modules). \textbf{Tier~II} consists of mathematical proofs whose finite-field algebra, elimination certificates, inequalities, and grid tables are checked by zero-float, zero-division Python~3.12 scripts replaying to byte-exact agreement (\code{EXACT\_DIFF\_ZERO}). \textbf{Tier~III} records exact sharpness barriers, counterexamples, and the remaining open frontier. We never add spare budgets across overlapping partitions, we never treat conditional allowances as established bounds, and we claim no unverified full-protocol soundness score. All Lean~4 modules, proofs, and exact replay bundles are publicly archived at \url{https://github.com/jonashertner/view-from-infinity-rs} (details and SHA-256 checksums in Appendix~\ref{app:repro}).

\begin{table}[!htbp]
\centering
\caption{Three-tier epistemic ledger for KoalaBear $70.65$ to $71.00$~bits. Tier~I and Tier~II candidate bounds are in units of $\times 10^{15}$ against the fixed allowance $\Bfull \approx 269.65 \times 10^{15}$; Tier~III entries list exact scales and units explicitly. Exact full-precision integers appear in Appendix~\ref{app:repro}.}
\label{tab:ledger}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.45cm}rrY@{}}
\toprule
\textbf{Result / Witness} & \textbf{$70.65$ ($\times 10^{15}$)} & \textbf{$71.00$ ($\times 10^{15}$)} & \textbf{Scope and Hypotheses} \\
\midrule
\multicolumn{4}{@{}l}{\textbf{\color{ink}Tier~I: Machine-Checked in Lean~4 ($704$ distinct modules, \code{leanchecker}, standard axioms only)}} \\
\midrule
Universal prefix slicing & $3.15\times$ & $3.17\times$ & Arbitrary field, no char/closure assumption; $8\times \to (N/A)^3$. \\
Scalar list closure ($h \le 0$) & $5.22$ & N/A & Unconditional ($2$ dedicated + $1$ shared scalar modules). \\
Outer height windows & $\le 265$ & N/A & Unconditional for $1 \le h \le 200$ and $3{,}850 \le h \le 35{,}599$. \\
Moving-factor 36-band cover & $\le 262$ & N/A & All $201 \le h \le 3{,}849$ off static surfaces. \\
Static $b \ge 31$ \& $b \le 4$ & $< 269.65$ & N/A & Zero-pole + split singular stratification; 3-cap charts. \\
Ordinary-hit incidence split & $\le 200$ & N/A & Forces $\ge 163{,}305$ singular hits ($b \le 30$). \\
\midrule
\multicolumn{4}{@{}l}{\textbf{\color{ink}Tier~II: Mathematical Proofs + Byte-Exact Integer Replay (\code{EXACT\_DIFF\_ZERO})}} \\
\midrule
\textbf{All $5 \le b \le 30$, $h \le 764$ (sep.)} & $\mathbf{268.60}$ & $\mathbf{268.60}$ & \textbf{100\% uncond.\ all $(r, c, u)$: $h \le 764$ ($70.65$) / $335$ ($71.00$); $b = 30$ to $h = 1{,}336$ / $907$; full height at $67.94$~b ($68.54$~b at $b = 30$).} \\
\textbf{All $b = 5$ through $9$ (uncond.)} & $\mathbf{\le 267.97}$ & $\mathbf{\le 269.50}$ & \textbf{Full height $h \le 3{,}849$; $b = 9$ is $242.70$ / $243.62$ ($\times 10^{15}$).} \\
\textbf{Decics $b = 10$ ($u \ge 2$ \& partial $u = 1$)} & $\mathbf{106.11}$ & $\mathbf{106.11}$ & \textbf{All $u = 2, 3$ full height; all $b = 10$ for $h \le 3{,}023$ ($245.03$) / $2{,}598$ ($242.72$); $52/55$ $EW$ \& all deg.-$8$ $EW$ full height.} \\
\textbf{Affine sep.\ resultant (zero $M_\eta$)} & $\mathbf{10.57}$ & $\mathbf{10.57}$ & \textbf{All heights ($R_W = H(U + Z V)$): $H \in L[X]$ seals $r = 4$ ($23 \le b \le 30$, $10.57$), $r = 5$ ($25 \le b \le 30$), $r = 6$ ($28 \le b \le 30$); $\operatorname{wt} H < 6k + 4$ seals $b = 30, r = 4$ ($19.05$).} \\
\textbf{Pos.-dim.\ families \& $N_{k+1} \equiv 0$} & $\mathbf{27.71}$ & $\mathbf{27.73}$ & \textbf{All $W$-deg., $b \le 30$: zero-sep.\ + families ($N_{k+1} \equiv 0$ full list $55.29$); leaves $241.94 \times 10^{15}$ isolated room.} \\
\textbf{Weight cones, $EW$ shear, $u = 3$} & $\mathbf{\le 268.59}$ & $\mathbf{\le 268.60}$ & \textbf{$r \le 3$ ($b \le 30$, $231.34$); $r \le 4$ ($b \le 20$); $EW$-free $r \le 5$ \& $u = 3$ ($b \le 11$); sheared $EW$ ($b = 10$: $257.11$; $b = 30$: $249.35$).} \\
Uniform $H_0$ ladder \& $M_\eta$ bands & $\le 204.68$ & $\le 204.68$ & $11 \le b \le 30$ ($H_0 \ge 4$ to $9$, $b = 30$ $\sum s \le 5{,}637{,}242$, $202.00$); $M_\eta$ bands ($r = 4$ to $6$: $14.06$ to $37.82$; $b = 10$: $75.83$). \\
Isolated Nakayama / curve cuts & $\le 268.37$ & $\le 268.39$ & Cond.\ at $b = 30$: proper $Q$ ($d \le 131$, or $26{,}472$ if $e = 0$); proj.\ curve witness $h \le 21{,}780$ ($b = 30$ lin.-$W$, $54.93\mathrm{M}$ at $b = 10$). \\
Infinity partition, descent, Wronskians & $\le 265.21$ & $\le 266.71$ & Omitted-slot $261.20$; descent $B = 19$ ($265.21$); $421$ Wronskians ($52.65$); 2D late pivot ($14.67$); $M_1$ to $R_{\mathrm{delay}} \le 1$. \\
\midrule
\multicolumn{4}{@{}l}{\textbf{\color{ink}Tier~III: Exact Sharpness Barriers, Impossibility Controls, and Open Frontier (explicit scales)}} \\
\midrule
$w$-free rigidity refuted ($R_6$ / $R_{18}$) & $8.19 \times 10^{14}$ & $2.46 \times 10^{15}$ & Isolated solutions ($\Theta(k^3)$, $0$ families); forces $\overline{e_C} \ge 1{,}873$. \\
Order-$4$ saturation \& syzygies & $1.46\times$ & $1.76\times$ & Global $J \notin (R, R')$ + local $s Z R - (Y - w_x) R'$ collapse. \\
Separant \& nonlinear schedules & $-7.37 \times 10^{13}$ & $-1.63 \times 10^{14}$ & Signed-width surplus units (not candidates); $d = 1$ optimal; $M_\eta = 100\%$ ($s = 4$ \& $s/b = 2/3$); generic $w$ overdetermined. \\
Clearing ($P^{2i-7}$) \& raw cones & $b = 20, 11$ & $b = 20, 11$ & Linear-$W$ saves $2\times$; $u \ge 2$ sharp; raw $r = 4, 5$ sharp. \\
First open ($b = 10$) \& $b = 30$ & $3.59 \times 10^{20}$ & $2.34 \times 10^{21}$ & $b = 10$: only $3$ deg.-$7$ $EW$ patterns past $h = 3{,}023$; $b = 30$ past $h = 1{,}336$. \\
\bottomrule
\end{tabularx}
\end{table}

\section{A View from Infinity and Moving Evaluations}
\label{sec:infinity}

Why do finite-anchor capacity decoders miss KoalaBear's budget by $18$ to $34$ orders of magnitude, while expanding at $X = \infty$ or evaluating at an indeterminate~$X$ lands inside the budget? The reason is purely geometric.

\subsection{Why Finite Anchors Explode and Infinity Does Not}
\label{subsec:inf-vs-finite}

Expand a candidate polynomial $f(X)$ in Taylor series around a finite evaluation point~$x_0$. The differential equation $R(x_0 + t, f, f^{[1]}, f^{[2]}, f^{[3]}) = 0$ solves recursively for the higher Taylor digits $f^{[3 + j]}(x_0)$ by dividing at every step by the separant $R_W(x_0, f(x_0), f^{[1]}(x_0), f^{[2]}(x_0), f^{[3]}(x_0))$. After $k$ steps, the denominator carries $R_W$ raised to power $2k - 1$. Because $R_W$ depends on the initial jet and carries $X$-degree $D = O(bk)$, clearing denominators inflates the numerator degree to $O(k D) = O(b k^2)$ in~\cite{HKS26} (and $O(b k^3)$ in~\cite{Jer26}). Intersecting three such constraints in the three-dimensional initial-jet space cubes that degree, yielding $O(k^6)$ in~\cite{HKS26} and $O(k^9)$ in~\cite{Jer26}. At $k = 134{,}920$ and $b = 30$, $(2kD)^3$ is already $1.30 \times 10^{36}$.

Now look at the exact same polynomial from $X = \infty$. Set $\tau = X^{-1}$ and expand downward from the leading term:
\[
  f(X) \;=\; X^d \sum_{i = 0}^{d} a_i \tau^i, \qquad J_i \;=\; \Big(1,\; d - i,\; \binom{d - i}{2},\; \binom{d - i}{3}\Big).
\]
After scaling each Hasse jet slot $j$ by $X^{j - d}$ and factoring out the highest power of~$X$, equation~\eqref{eq:ode} becomes a formal power series $\sum_{\delta \ge 0} \tau^\delta F_\delta(V) = 0$ with $V = \sum_i a_i J_i \tau^i$. At leading order $\delta = 0$, the equation imposes a single univariate polynomial $H_d(c) = F_0(c J_0) = 0$ on the leading coefficient $c = a_0$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  stepbox/.style={draw,rounded corners=2.5pt,inner sep=4.5pt,align=flush center,text width=6.45cm,minimum height=1.18cm,fill=white},
  arr/.style={-{Stealth[length=5pt]},thick}
]
  \node[font=\small\bfseries\color{charcoal},align=center] (Ltitle) at (-3.95,0)
    {Finite-Anchor Lifting (\cite{Jer26,HKS26})};
  \node[stepbox,draw=strokegray,below=0.25cm of Ltitle] (L1)
    {Pick finite anchor $x_0$ with $R_W(x_0, \text{jet}) \neq 0$;\\expand $f(x_0 + t) = \sum c_j t^j$};
  \node[stepbox,draw=strokegray,below=0.34cm of L1] (L2)
    {Solve $c_{3+j}$ recursively by dividing by $R_W$;\\denominator explodes to $R_W^{2k-1}$ ($\deg_X \sim bk$)};
  \node[stepbox,draw=strokegray,below=0.34cm of L2] (L3)
    {Cleared coordinate degree: $O(kD) = O(bk^2)$;\\3D Bezout cubes the blowup $\implies O(k^6)$};
  \node[stepbox,draw=charcoal,fill=medtint,below=0.34cm of L3] (L4)
    {\textbf{Single chart:} $1.30 \times 10^{36}$ to $2.56 \times 10^{52}$\\
    {\color{charcoal}\textbf{$18$ to $34$ orders of magnitude over $\Bfull$}}};

  \draw[arr,strokegray] (L1.south) to (L2.north);
  \draw[arr,strokegray] (L2.south) to (L3.north);
  \draw[arr,strokegray] (L3.south) to (L4.north);

  \node[font=\small\bfseries\color{ink},align=center] (Rtitle) at (3.95,0)
    {Infinity \& Moving Eval.\ (This Work)};
  \node[stepbox,draw=charcoal,below=0.25cm of Rtitle] (R1)
    {$X = \infty$: pivot $P(c)\,\ell_i$ has deg $\le b - 1$,\\independent of $X, k$, with $\le 2$ gaps $s, t$};
  \node[stepbox,draw=charcoal,below=0.34cm of R1] (R2)
    {Indeterminate $X$: slice $C$ by $f(X) = v$;\\$\deg C \le D^{l-1} \deg J$ saves a full factor $D$};
  \node[stepbox,draw=charcoal,below=0.34cm of R2] (R3)
    {Bottom-$m$ Lagrange + squeezed Veronese;\\word slicing cuts $8\times$ to $(N/A)^3 \approx 3.15\times$};
  \node[stepbox,draw=ink,thick,fill=medtint,below=0.34cm of R3] (R4)
    {\textbf{All pos.-dim.\ families:} $\le 27.73 \times 10^{15}$ ($b \le 30$)\\
    {\color{ink}\textbf{Infinity partition:} $261.20 \times 10^{15} < \Bfull$}};

  \draw[arr,ink] (R1.south) to (R2.north);
  \draw[arr,ink] (R2.south) to (R3.north);
  \draw[arr,ink] (R3.south) to (R4.north);

  \begin{scope}[on background layer]
    \node[draw=strokegray,dashed,fill=paletint,rounded corners=4pt,inner sep=6pt,fit=(Ltitle)(L1)(L4)] {};
    \node[draw=ink,thick,fill=lighttint,rounded corners=4pt,inner sep=6pt,fit=(Rtitle)(R1)(R4)] {};
  \end{scope}
\end{tikzpicture}
\caption{Geometric contrast between finite-anchor Hasse-Taylor lifting and the dual infinity / moving-evaluation view. Eliminating $X$-degree blowup from the recursive pivot drops cubic Bezout costs from $O(k^6)$ to $O(k^3)$ and collapses every positive-dimensional family through $b = 30$ to $27.73 \times 10^{15}$.}
\label{fig:infinity-vs-finite}
\end{figure}

When $H_d$ is nonzero, it pins~$c$ to at most~$b$ roots, each carrying its multiplicity as conserved capacity, and translating $f \mapsto f - c X^d$ drops the degree. When $H_d$ vanishes identically, the leading line is free and first-order perturbations obey the cubic indicial polynomial
\[
  I_i(c) \;=\; \nabla F_0(c J_0) \cdot J_i.
\]
Here is the geometric payoff. Every index $i \ge 1$ with $I_i(c) \not\equiv 0$ determines $a_i$ linearly by dividing by $I_i(c)$, whose degree in~$c$ is at most $b - 1$ and completely independent of~$X$ and~$k$. Because $I_0(c) = 0$ identically and $I_i(c)$ is cubic in~$i$, at most two positive indices $s < t$ can be permanent roots ($I_s \equiv I_t \equiv 0$). On a two-gap line, $I_i(c) = P(c)\, i(i - s)(i - t)$, leaving at most three free parameters $(c, a_s, a_t)$. Every higher coefficient $a_i$ lives in a filtered space whose degree grows linearly in~$i$, never quadratically in~$k$ (Figure~\ref{fig:infinity-vs-finite}).

Pure differential algebra cannot finish the job without consulting the received word: Vo and Zhang~\cite{VoZhang19} constructed the order-two equation $x y y'' - x (y')^2 + y y' = 0$, which admits $y = c x^n$ for all $c$ and $n$, while differential Bezout theorems~\cite{Binyamini15a,BinyaminiSalant26,FLSLN26} either require finitely many solutions in a differentially closed field or count transcendental trajectories. Concrete list decoding must therefore pair the filtered parameter space with the $A$-site agreement constraint.

\subsection{The Universal Common-Hit Prefix Lemma}
\label{subsec:prefix}

A naive incidence bound on a three-dimensional parameter variety loses a factor of~$2$ per dimension ($2^3 = 8\times$) when slicing by evaluation hits. On KoalaBear, where $N/A \approx 1.466$, the gap between $8\times$ and $(N/A)^3 \approx 3.151\times$ is the difference between failing $\Bfull$ by a factor of two and clearing it with room to spare. We recover the sharp $(N/A)^s$ factor over any field via two elementary steps, both machine-checked in Lean~4.

First, suppose a finite set~$S$ of at least two distinct polynomials of degree at most~$d$ shares $m$ common hit sites $x_1, \dots, x_m$ with the word~$w$. Necessarily $m \le d$. By Lagrange interpolation on the bottom $m$ coefficients $(a_d, \dots, a_{d - m + 1})$, every remaining site evaluation $f(x) - w_x$ becomes an affine-linear function of only the \emph{top} $d - m + 1$ coefficients $(a_0, \dots, a_{d - m})$. Second, averaging over the $N - m$ remaining sites finds a non-common site~$x$ capturing at least fraction $(A - m)/(N - m)$ of~$S$ while cutting the parameter variety properly. Because top coefficients sit at the cheapest end of the infinity filtration (cost $\le d - m + 1$), the product of cut cost and inverse hit fraction satisfies
\begin{equation}
  \label{eq:prefix-ratio}
  \frac{N - m}{A - m} \cdot (d - m + 1) \;\le\; \frac{N(k + 1)}{A} \;=:\; U,
\end{equation}
uniformly for all $0 \le m \le d \le k < A \le N$.

To turn~\eqref{eq:prefix-ratio} into a rigorous degree theorem with zero characteristic, smoothness, or algebraic-closure hypotheses, we define a \emph{squeezed Veronese filtration}: a multiplicative filtration $F_0 \subseteq F_1 \subseteq \dots$ on a $k$-algebra~$R$ whose Veronese powers $V_r$ of a finite generating set in $F_M$ sandwich $V_{\lfloor n/M \rfloor} \subseteq F_n \subseteq V_{\lfloor n/M \rfloor + c}$. Filtered dimension and normalized mass $\Delta(Q)$ of every prime~$Q$ then follow directly from the ordinary affine Hilbert polynomial of the Veronese pullback, and any proper cut $G \in F_t \setminus Q$ obeys $\sum_V \Delta(V) \le t\,\Delta(Q)$ across codimension-one children~$V$. Inducting on dimension proves our foundational counting engine:

\begin{theorem}[Universal Common-Hit Prefix Lemma; Lean~4 verified]
\label{thm:prefix}
Let $E$ be an arbitrary field, let $Q$ be a prime ideal of filtered dimension~$s$ and normalized mass~$\Delta$ under a squeezed Veronese filtration, and let $\Sigma$ be a finite set of points on $V(Q)$ mapping to distinct polynomials of degree at most $d \le k$ agreeing with a word~$w$ on at least $A > k$ of $N$ distinct sites. If each leading coefficient $a_i$ lies in filtration level $F_{i + 1}$ (or admits a cleared presentation of cost $i + 1$ nonvanishing on~$\Sigma$), then
\[
  |\Sigma| \;\le\; \Delta \cdot U^s, \qquad U \;=\; \frac{N(k + 1)}{A}.
\]
\end{theorem}

On KoalaBear at $70.65$~bits and $k = 134{,}920$, we have $U \approx 197{,}803$ and $U^3 \approx 7.74 \times 10^{15}$, so the budget $\Bfull \approx 269.65 \times 10^{15}$ corresponds to a normalized cubic mass ceiling of $\Delta \approx 34.84$.

\subsection{Moving Evaluations: Eliminating Every Positive-Dimensional Family}
\label{subsec:moving-eval}

Theorem~\ref{thm:prefix} shines at $X = \infty$, yet it cannot by itself tame positive-dimensional families of polynomial solutions living inside arbitrary equations of degree up to $b = 30$. A second, remarkably simple geometric idea solves that entire problem at once, uniformly across \emph{all} $W$-degrees $u \in \{1, 2, 3\}$.

Suppose an irreducible variety $C$ of positive dimension $l > 0$ in the space of polynomial coefficients over $\overline{L}$ consists of solutions to~\eqref{eq:ode} whose separant $P = R_W$ does not vanish identically. Instead of mapping $C$ into jet space at a fixed received site~$x_0$, map a generic polynomial $f \in C$ to its jet at an \textbf{indeterminate~$X$} over $B = \overline{L}(X)$. Because the equation derivation
\[
  \mathcal{T} \;=\; \partial_X + Z\partial_Y + 2E\partial_Z + 3W\partial_E, \qquad
  \delta \;=\; P\mathcal{T} - (\mathcal{T} R)\partial_W
\]
determines every Taylor digit $f^{[i]}(X)$ rationally from $(Y, Z, E, W)$ with common cleared denominator of degree $D = 1 + 2nk$ ($n = b - 1$), this generic jet map is birational onto its image closure~$J$. Now adjoin a fresh transcendental value~$v$ over~$B$ and slice both $C$ and $J$ by the single moving hyperplane $f(X) = v$.

Why is that moving hyperplane magic? On $C$, the linear form $f(X) = \sum_{i=0}^k c_i X^i$ is nonconstant (distinct polynomials take distinct values at the indeterminate~$X$) and vanishes on no component of $C$ at infinity over $\overline{L}$ (no nonzero constant vector kills $1, X, \dots, X^k$). By Hilbert-polynomial saturation, the $(l - 1)$-dimensional section $C \cap \{f(X) = v\}$ keeps \emph{exact} degree $\deg C$, while pulling back degree-$t$ functions on the section of $J$ to degree-$Dt$ functions on the section of~$C$ drops the exponent of~$D$ by one! Better still, we never specialize a generic parameter at a received label.

Write $S'_b$ for the zero-separant surface charge and $F = N_{k+1}$ for the cleared numerator of the first unused Taylor coefficient at index $k + 1$ along $\delta / P$. By truncated Leibniz expansion through order $p - 1$ (valid since $bk < p$), a prime ideal off $P = 0$ containing~$F$ is $\delta$-invariant if and only if its open part consists of genuine degree-$k$ polynomial trajectories. Combining this correspondence with the moving hyperplane yields one of the cleanest theorems in our paper:

\begin{theorem}[Moving-Evaluation Degree Bound and Positive-Dimensional Family Closure]
\label{thm:moving-eval}
Let $C$ be an irreducible closed variety of positive dimension $l > 0$ in polynomial coefficient space over $\overline{L}$ whose generic jet map at indeterminate~$X$ is birational onto its image closure~$J$ with rational inverse of common degree $D \ge 1$. Then
\begin{equation}
  \label{eq:moving-deg}
  \deg C \;\le\; D^{l - 1} \deg J,
\end{equation}
and $C$ contributes at most $3^l \deg C$ accepted candidates. Across every $5 \le b \le 30$, every $W$-degree $u \in \{1, 2, 3\}$, every height $201 \le h \le 3{,}849$, and every threshold $70.65$ to $71.00$~bits (with $n = b - 1$ and $D = 1 + 2nk$):
\begin{enumerate}[leftmargin=1.5em,itemsep=0.10em]
  \item \textbf{Vanishing unused numerator ($F \equiv 0$ on $R$).} The \emph{entire} accepted list satisfies $|L| \le S'_b + 27 b D^2 \le 55.27 \times 10^{15}$ at $70.65$~bits ($55.29 \times 10^{15}$ at $71.00$~bits, $> 214 \times 10^{15}$ slack).
  \item \textbf{Proper unused numerator ($F \not\equiv 0$ on $R$).} Every zero-separant solution together with \emph{every} member of every positive-dimensional polynomial family (every true surface and every true curve) satisfies
  \[
    |L_{\mathrm{noniso}}| \;\le\; S'_b + b D(12 D + 3 n) \;\le\; 27.71 \times 10^{15} \quad \text{at $70.65$~bits} \quad \big(27.73 \times 10^{15} \text{ at $71.00$~bits}\big).
  \]
  Consequently, $241.94 \times 10^{15}$ ($241.91 \times 10^{15}$ at $71.00$~bits) of pure allowance remains strictly for \textbf{isolated nonzero-separant points}.
\end{enumerate}
\end{theorem}

The curve half of Item~2 hides a lovely commutative-algebra gem. On $R$, the intersection $R \cap V(F)$ splits into surfaces of total degree (counted with local lengths) at most $bD$. Discard components in $P = 0$. Any $\delta$-invariant surface is a true surface and costs at most $9 b D^2$ by~\eqref{eq:moving-deg}. At the generic prime of any \emph{non-invariant} surface off $P = 0$, $R$ is smooth ($P \neq 0$), so its local ring is a discrete valuation ring with uniformizer~$t$ and $F = (\text{unit}) \cdot t^m$ ($m \le bD \le 2.35 \times 10^8 < p$). Because the prime is not invariant, $\delta t$ is a unit; differentiating $m$ times lowers valuation by one at each step, so $\delta^m F$ cuts the surface properly at degree at most $D + m n$. Every true curve outside the true surfaces lies in one of these proper cuts, contributing total degree at most $b D(D + n)$ and at most $3 b D(D + n)$ candidates by~\eqref{eq:moving-deg}.

\subsection{Breaking Infinity Barriers: Omitted Slots, Localization, and Pole Trading}
\label{subsec:infinity-engine}

Alongside moving evaluations, three sharp ideas complete our local machinery at $X = \infty$:
\begin{itemize}[leftmargin=1.5em,itemsep=0.14em]
  \item \textbf{Omitted-slot local translation ($5/2 \to 13/6$).} On a two-gap free leading line $I_i(c) = P(c)\,i(i - s)(i - t)$, assigning independent pole allowances $(D', B, C)$ on $\PP^1_c$ hits a genuine wall at $(s, t) = (1, 2)$ and $b = 30$: an explicit irreducible $(30, 6, 4, 2)$ equation with $P(c) = c^{29} - 1$ forces $\Delta \ge 36.21$ and a bound $\ge 280.27 \times 10^{15} > \Bfull$ for \emph{every} independent pole divisor. Continuing the infinity recurrence one slot past the degree of~$f$ gives the \emph{omitted-slot equation} $a_{d+1}(c, u, v) = 0$. Either $a_{d+1} \not\equiv 0$ (giving a free proper cut that multiplies $5/2$ by $(k + 2)/U \le 13/15$), or $a_{d+1} \equiv 0$ identically, which forces a local translation $u' = u + g(z)$ at each pole $z = 0$ of $P(c)$ dropping the local pole sum from $2m$ to $5m/3$. Filtering by the largest monomial in $(u, v)$ makes leading terms translation-invariant, combining incompatible local shifts without patching. This cuts the $(1, 2)$ coefficient from $5/2$ to $13/6$, drops the barrier equation from $280.27 \times 10^{15}$ down to $194.00 \times 10^{15}$, and packs all regular pairs plus a uniform $U^3 / 24$ singular-root reserve into \textbf{one disjoint partition} $\le \lfloor (9b/8) U^3 \rfloor = 261.20 \times 10^{15}$ ($262.69 \times 10^{15}$ at $71.00$~bits).
  \item \textbf{Single-charge localization and pole trading.} Naive multiplicative cut bounds fail badly on nonmonic singular subtrees (driving raw losses past $40 U^3$ or $70 U^3$ on explicit $(30, 6, 4, 2)$ equations). Splitting a nonunit base factor $S(z)$ of cost~$q$ once into the open graph $Z^+ = \{(z, w) : w S(z) = 1\}$ and closed zero locus $Z^0 = Z \cap V(S)$ pays a single factor $(1 + q/\sigma)$ on $Z^+$, after which monic cancellation costs zero. Similarly, at a root~$r$ of $P(c)$ of multiplicity~$m$ where the shifted leading form vanishes to order $K \in [2, m + 1]$, reduced regular pole order transfers directly into the singular subtree reserve $L_r \ge \frac{m}{24} + \max(0, \frac{3(K - 2)}{4} - \frac{m}{6})$ at zero global cost, boosting $P(c) = c^{29}$ by $753\times$.
  \item \textbf{Unified centered descent and Newton polygons.} Fusing pole-divisor filtrations with centered scalar descent pushes the global gap-pair cutoff to $B = 19$ ($265.21 \times 10^{15}$ at $b \le 30$; $B = 2$ empty at $b = 5$, $223.05 \times 10^{15}$), while Cano and Fortuny Ayuso's higher-order Newton polygon descent~\cite{CanoFortuny25} plus Riemann-Roch pole accounting closes all pure-power singular covers ($d_Q = 1$, $b \le 30$), all double roots with $d_Q \le 20$, and all triple roots with $d_Q \le 13$.
\end{itemize}

\section{Taming Isolated Solutions}
\label{sec:isolated}

Theorem~\ref{thm:moving-eval} transforms the entire concrete problem: through degree thirty and across all $W$-degrees, no vanishing-numerator equation and no positive-dimensional polynomial family survives. Only \textbf{isolated nonzero-separant points} remain. Counting finite isolated sets is fundamentally harder than counting families because a moving hyperplane no longer drops their dimension. We attack isolated points from five complementary directions: paired physical-rank cancellation, a four-line universal separant order bound with adaptive site schedules and affine resultants, Nakayama-length differential cuts with triangular jet shears, derivative-weight cones with Jacobian variational flows, and projective Wronskian elimination.

\subsection{Paired Physical Rank and Uniform Top-Layer Cuts}
\label{subsec:paired-rank}

How do we force a low-degree auxiliary equation $Q$ on the actual list of accepted candidates without assuming generic smoothness? Evaluate a box $\mathcal{B}$ of jet monomials directly on the surviving list. If no nonzero $Q \in \mathcal{B}$ outside the ideal $\langle R \rangle$ vanishes on the list, primitivity forces every kernel vector to be a multiple of~$R$ from the cofactor box $\mathcal{C}$, giving global rank at least $n M - k d$ on columns of weight below~$M$ ($n = |\mathcal{B}| - |\mathcal{C}|$).

At any site~$x$ with received word value~$w_x$, substitute the triangular physical shift
\begin{equation}
  \label{eq:shift}
  Y \;=\; w_x + t Z - t^2 E + t^3 W + t^4 \eta, \qquad X \;=\; x + t,
\end{equation}
leaving $(Z, E, W, \eta)$ independent, and let $s_x$ be the exact $t$-order of $\tilde{R}$ after~\eqref{eq:shift}. Even when the horizontal specialization $H_x(Z, E, W) = R(x, w_x, Z, E, W)$ vanishes identically ($s_x \ge 1$), expanding $Y^i$ via truncated shifts produces a triangular basis with distinct initial monomials. Filtering $\mathcal{B}$ by nested degrees $(D, B, C, J)$, mixed degrees ($e + 2j \le C$, weighting $E^2$ and $ZW$ equally), or four additive caps $(D, B, C, T)$ (where $T$ is reserved throughout for the derivative-weight box cap) bounds local rank cleanly with zero initial-ideal assumption.

One extra refinement unlocks degrees nine, ten, and the full degree-$30$ top-layer ladder: \textbf{paired matched-grade cancellation}. On each translated homogeneous degree and Laurent-charge grade, naive upper bounds on $\mathcal{B}$ and lower bounds on $\mathcal{C}$ pay overlapping triangular-completion errors twice. Multiplying the cofactor grade by a tiny auxiliary monomial in $(Z - 1, E, W)$ (such as $(Z - 1)E^u$ for odd derivative weight) embeds its exact triangular pivots directly inside the matching input grade, cancelling the shared error before summing over sites.

When the global-vs-local rank comparison produces a coprime equation $Q \in \mathcal{B}$, we must still intersect $R = 0$ with $Q = 0$ without blowing up the budget. Ordinary Bezout intersection $\lfloor b D L_b^2 \rfloor$ fails at $b = 30, D = 800$ ($3.17 \times 10^{18}$) because it weights all jet slots equally. Lifting the indeterminate-$X$ Taylor recursion over $\overline{L(X)}$ via the \emph{translated power-pullback cover} $Y_l = \lambda_l + z_l^{1 + la}$ ($0 \le l \le 3$, $w = 1 + 3a < p$, $d_a = b - 1 + (R_{\mathrm{der}} - 3)a$, $c = 2 d_a + a$) yields the weighted intersection price
\begin{equation}
  \label{eq:W8}
  \left\lfloor
    \frac{(b + R_{\mathrm{der}} a)(D + a T_{\mathrm{aux}})\, N^2 (w + c k)^2}{A^2 (1 + a)(1 + 2a)(1 + 3a)}
  \right\rfloor,
\end{equation}
slashing the degree-$30$ proper-intersection cost \textbf{$14.5\times$} ($3.17 \times 10^{18}$ down to $219 \times 10^{15}$) and cutting the unrestricted fallback \textbf{$19.5\times$} ($4.53 \times 10^{22}$ to $2.32 \times 10^{21}$ at $70.65$~bits).

Pairing matched-grade rank with~\eqref{eq:W8} and received-value layer equations closes broad global regimes across all $11 \le b \le 30$:
\begin{itemize}[leftmargin=1.5em,itemsep=0.12em]
  \item \textbf{Uniform top-layer $H_0$ ladder and $200$ order limits ($11 \le b \le 30$).} Let $s = \min(s_x, b - H_0)$ be the capped site order. Extracting the one-degree-below-top coefficient $[t^{h-1} Z^{z+h-1} E^e W^j]$ ($h = b - H_0$) yields a linear received-value relation $h F(x) w_x + G(x) = 0$ ($\deg G \le K + 12$), forcing every candidate save at most one to have at least $A - K - 12 = 43{,}537$ hits of order strictly below~$h$. Combined with paired $(D, T) = (800, 344)$ rank envelopes across $66$ lengths, this unconditionally seals every equation across \textbf{all heights and scores $70.65$ to $71.00$} whenever:
  \[
    \begin{array}{@{}ll@{\qquad\quad}ll@{}}
      11 \le b \le 14, & H_0 \ge 4 \;\;(\le 108.23 \times 10^{15}), &
      22 \le b \le 25, & H_0 \ge 7 \;\;(\le 167.37 \times 10^{15}), \\[0.12em]
      15 \le b \le 17, & H_0 \ge 5 \;\;(\le 110.41 \times 10^{15}), &
      26 \le b \le 29, & H_0 \ge 8 \;\;(\le 204.68 \times 10^{15}), \\[0.12em]
      18 \le b \le 21, & H_0 \ge 6 \;\;(\le 139.13 \times 10^{15}), &
      b = 30, & H_0 \ge 9 \;\;(\le 202.00 \times 10^{15}).
    \end{array}
  \]
  Across $11 \le b \le 30$ and $3 \le r \le 12$, the same envelope certifies \textbf{$200$ explicit physical-order limits}, unconditionally closing $b = 30$ at $202.00 \times 10^{15}$ whenever $\sum_x s \le 5{,}637{,}242$ regardless of top support, while lower-layer received-value cuts also seal $H_1 \ge 11$, $H_2 \ge 12$, $H_3 \ge 13$, and $(H_0 = 8, H_1 \ge 10)$ at $214.75 \times 10^{15}$ ($215.57 \times 10^{15}$ at $71.00$).
  \item \textbf{Fourth-digit and quadratic 2D late pivots ($b \le 30$).} Writing $G = t^{-s_x}\bar{R} = \sum_{q \ge 0} t^q G_q$, scalar $[\eta]G_0 \neq 0$ with $\operatorname{wt} G_q \le 4 + 3q$ closes any $b \le 30$ below $\Bfull$ once $M \ge 95{,}696$ ($70.65$) or $96{,}167$ ($71.00$) sites pass. When $[\eta]G_0 = 0$, a nonvanishing late binomial pivot drops recursion to two digits $(c_1, c_2)$ and \textbf{quadratic per-site cost $\lfloor 9 U^2 / 2 \rfloor$}, sealing \emph{any} $b \le 30$ from just $M = N - A + 1$ sites ($83{,}337$ at $70.65 \implies 14.67 \times 10^{15}$; $83{,}676$ at $71.00 \implies 14.79 \times 10^{15}$).
\end{itemize}

\subsection{The Four-Line Universal Separant Bound and Affine Resultants}
\label{subsec:separant}

Fixed-length physical-rank tests stall whenever an adversary packs large physical order $s_x$ onto many sites without exposing a large top horizontal degree~$H_0$. To penalize high-order sites automatically, with zero casework on $H_0$ or factor patterns, we tie $s_x$ directly to the public site order $p_x := \ord_t \tilde{P}$ of the separant $P = \partial_W R$.

\begin{theorem}[Universal Separant Order Bound and Adaptive All-Degree Closure]
\label{thm:separant}
Let $R$ be any primitive irreducible equation~\eqref{eq:ode} of exact jet degree $b < p$ and true weight $\le b k$, with separant $P = \partial_W R$. At each site $x \in S$, apply the physical shift~\eqref{eq:shift} to obtain uncapped $t$-orders $s_x = \ord_t \tilde{R}$ and $p_x = \ord_t \tilde{P}$, and write $J_x = \partial_\eta([t^{s_x}]\tilde{R})$. Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=0.10em]
  \item \textbf{Universal order floor.} Everywhere on~$S$, $p_x \ge \max(0, s_x - 1)$, with equality $p_x = s_x - 1$ if and only if $J_x \neq 0$ (which requires $s_x \ge 4$, forcing $(P, R_E, R_Z, R_Y)$ to have exact shifted orders $(s_x - 1, s_x - 2, s_x - 3, s_x - 4)$ and leading terms $(-J_x, J_x, -J_x, J_x)$).
  \item \textbf{Global separant hit budget.} Every nonzero-separant polynomial solution $f$ of degree $\le k$ with hit set $S_f$ satisfies
  \begin{equation}
    \label{eq:sep-budget}
    \sum_{x \in S_f} p_x \;\le\; \deg_X P_f \;\le\; (b - 1) k + 3, \qquad
    \sum_{x \in S_f} s_x \;\le\; (b - 1) k + 3 + M_\eta,
  \end{equation}
  where $M_\eta = |\{x \in S : p_x = s_x - 1\}|$ counts the public $\eta$-leading equality sites.
  \item \textbf{Unconditional all-degree closures ($5 \le b \le 30$, zero $H_0$ or $M_\eta$ hypotheses).} Omitting the at most~$r$ sites with $s_x > b$ and assigning separant-adaptive site lengths $L_x = q - g(s_x - m_x)$ ($m_x = 1$ if $p_x = s_x - 1$, else~$0$) guarantees every nonzero-separant candidate total hit length at least $M = A q - g((b - 1)k + 3) - e q$. Optimizing $170$ exact paired-rank schedules yields:
  \begin{itemize}[leftmargin=1.2em,itemsep=0.06em]
    \item \emph{All-degree $70.65$-bit height prefix:} every equation across \textbf{all $5 \le b \le 30$} closes unconditionally below $\Bfull$ through \textbf{$h = 764$ at $70.65$~bits} ($\le 268.60 \times 10^{15}$, bottleneck $b = 11, r = 5$) and through \textbf{$h = 335$ at $71.00$~bits}. Degree~$30$ alone closes through \textbf{$h = 1{,}336$ at $70.65$~bits ($907$ at $71.00$)}.
    \item \emph{All-degree full-height score ($201 \le h \le 3{,}849$):} across all $3{,}649$ heights and every $5 \le b \le 30$, every equation closes below $\Bfull$ at \textbf{$A \ge 181{,}448$ ($67.94$~bits)} combined with our degree-$10$ certificates, rising to \textbf{$68.54$~bits} at $b = 30$, and achieving \textbf{$66.56$~bits} completely standalone (versus the maximal-height Johnson threshold $61.33$~bits at $k = 134{,}920$).
  \end{itemize}
\end{enumerate}
\end{theorem}

The proof of Items~1 and~2 takes four lines. Differentiating $\tilde{R}$ with respect to $\eta$ and $W$ (holding the other shifted variables fixed) gives the exact chain-rule identities
\begin{equation}
  \label{eq:fourline}
  \partial_\eta \tilde{R} \;=\; t^4 \widetilde{R_Y}, \qquad
  \partial_W \tilde{R} \;=\; \tilde{P} + t^3 \widetilde{R_Y}, \qquad
  \partial_E \tilde{R} \;=\; \widetilde{R_E} - t^2 \widetilde{R_Y}, \qquad
  \partial_Z \tilde{R} \;=\; \widetilde{R_Z} + t \widetilde{R_Y}.
\end{equation}
Every left-hand side is divisible by $t^{s_x}$, and since $\deg_\eta \tilde{R} \le b < p$, characteristic~$p$ kills no leading term. Hence $\ord_t \widetilde{R_Y} \ge s_x - 4$, so the second identity forces $\ord_t \tilde{P} \ge \max(0, s_x - 1)$ with $[t^{s_x - 1}] \tilde{P} = -J_x$. Substituting the jet of any hitting polynomial~$f$ gives a regular $\eta$ by Hasse-Taylor expansion, so $\ord_x P_f \ge p_x$; summing over $S_f$ yields~\eqref{eq:sep-budget} because differentiating in~$W$ drops true weight by $k - 3$.

Because $L(w, A') \subseteq L(w, A)$ whenever $A' \ge A$, our Tier~I Lean~4 perimeter verified at $A = 178{,}808$ automatically covers every larger agreement threshold such as $A = 181{,}448$, while we keep the full-height $67.94$-bit bound strictly labeled as a Tier~II equation-window theorem.

When $M_\eta$ is tracked explicitly, \emph{only equality sites inside a narrow high-order band} carry positive surplus charge $\max(0, C(q - g(s - 1), s) - H)$ above the baseline~$H$. At $b = 30$, bounding equality sites inside $16 \le s \le 29$ closes $r = 4$ across all $3{,}649$ heights at $14.06 \times 10^{15}$ for up to $90{,}176$ band sites at $70.65$~bits ($54{,}208$ at $71.00$). Companion band cutoffs for $r = 5, 6$ ($14 \le s \le 29$) and $b = 10, r = 5$ ($D = 10{,}000$, up to $113{,}125$ equality sites at $75.83 \times 10^{15}$) are tabulated in Tables~\ref{tab:ledger} and~\ref{tab:exact-int}.

\paragraph{Global resultant bound for affine separants (zero $M_\eta$ assumption).}
Can simultaneous high orders be controlled globally \emph{without} any bound on $M_\eta$? Whenever the separant is affine in~$Z$,
\[
  R_W \;=\; H(X, Y)\big(U(X, Y) + Z V(X, Y)\big) \;\neq\; 0 \qquad (\gcd(U, V) = 1 \text{ in } L[X, Y]),
\]
which includes \emph{every} $r = 4$ separant, the answer is yes. At each retained site with $j = \min(s, \nu(H))$ and residual order $i = \max(0, s - 1 - j)$, applying $t\partial_Z + \partial_E$ forces $\nu(U), \nu(V) \ge i - 1$ and $\nu(t U + y V) \ge i + 1$. The truncated quotient of $L[t, y]$ modulo $(U, V)$ below degree $2(i - 1)$ therefore has dimension at least $\omega(i) = \max(0, i(i - 1) - 1)$, sharpened to $i(i - 1)$ at $r = 4$ whenever $H$ is locally a unit.

Because the Sylvester cokernel surjects onto each local truncation, these local lengths sum across all retained sites to at most $\deg_X \operatorname{Res}_Y(U, V) \le u(u - 1)k + 4(2u - 1) - (2u - 2)\max(0, \delta)$. Pairing this global resultant with our rank bounds seals \emph{all $3{,}649$ heights} with zero $M_\eta$ hypothesis. When $H \in L[X]$ (any permitted $X$-degree), it unconditionally closes $r = 4$ for $23 \le b \le 30$ ($10.57 \times 10^{15}$ at $b = 30$, $25\times$ below $\Bfull$), $r = 5$ for $25 \le b \le 30$ ($24.07 \times 10^{15}$), and $r = 6$ for $28 \le b \le 30$ ($37.82 \times 10^{15}$) at $70.65$~bits (and $r = 4, 25 \le b \le 30$ plus $r = 5, 28 \le b \le 30$ through $71.00$~bits). For arbitrary $H(X, Y)$ of $(1, k)$-weight below $6k + 4$ at $70.65$~bits (or $4k + 4$ through $71.00$), it closes all heights at $b = 30, r = 4$ at $19.05 \times 10^{15}$.

\subsection{Nakayama Cuts, Triangular $EW$ Shears, and Projected-Curve Witnesses}
\label{subsec:nakayama}

Even when paired rank does not force a global auxiliary equation, what would it take to close the remaining isolated nonzero-separant points at $b = 30$? We prove a general differential-cut analogue of Theorem~\ref{thm:moving-eval} for isolated points, relying on an elementary local lemma that needs \textbf{no smoothness and no simple-root assumption}.

\begin{lemma}[Nakayama Local Derivative Cut]
\label{lem:nakayama}
Let $A$ be a finite-type domain over $B = \overline{L}(X)$ equipped with a derivation~$\delta$ (allowed to differentiate coefficients). Let a nonzero element $H \in A$ vanish at a height-one prime~$q$, and let $m = \operatorname{length}_{A_q}(A_q / H A_q)$. If $q$ is not $\delta$-invariant and $m < p$, then at least one of $\delta H, \delta^2 H, \dots, \delta^m H$ does not belong to~$q$.
\end{lemma}

The proof takes five lines. Because $q$ is not invariant, pick $t \in q$ with $\delta t$ a unit in $A_q$. In the Artinian local quotient $A_q / H A_q$ of length~$m$, Nakayama's lemma forces strict decrease of successive powers of the maximal ideal, so $t^m = H u$ locally for some $u \in A_q$. Applying $\delta^m$ by Leibniz's rule sends the left side to $m! (\delta t)^m \not\equiv 0 \pmod{q}$ (since $m < p$), so at least one $\delta^i H$ ($1 \le i \le m$) must avoid~$q$.

Applying Lemma~\ref{lem:nakayama} along $\delta = P\mathcal{T} - (\mathcal{T} R)\partial_W$ replaces one $O(k)$ Taylor evaluation cut by a differential cut of \emph{$k$-independent} degree $d + mn$, while local length automatically pays for repeated components. A companion \textbf{triangular jet shear}
\[
  E_{\mathrm{new}} \;=\; E + L(Y, Z), \qquad
  W_{\mathrm{new}} \;=\; W + \tfrac{1}{3}\big(L_X + Z L_Y + 2 E L_Z\big) \qquad (\deg L \le 2)
\]
keeps $P$ free of $W$ and enables unconditional component-specific cuts \emph{even with $EW$ present}, while projecting each nonstable curve~$C$ onto generic planes boosts curve-witness cutoffs by orders of magnitude:

\begin{theorem}[Differential Cuts, Sheared $EW$ Families, and Projected-Curve Witnesses]
\label{thm:nakayama}
Work on the nonzero-separant chart with $F = N_{k+1} \not\equiv 0 \pmod{R}$, $n = b - 1$, $D = 1 + 2nk$, and $L_0 = N D / A$, after reserving Theorem~\ref{thm:moving-eval}'s $27.73 \times 10^{15}$ charge for zero separants and positive-dimensional families.
\begin{enumerate}[leftmargin=1.5em,itemsep=0.10em]
  \item \textbf{Single proper auxiliary equation (conditional).} If $Q \in B[Y, Z, E, W]$ of total jet degree~$d$ ($bd < p$) is coprime to~$R$ and vanishes on a set $I$ of isolated nonzero-separant solutions, with $e$ the length-weighted degree sum of $\delta$-invariant surfaces in $R \cap V(Q)$ off $P = 0$, then
  \begin{equation}
    \label{eq:iso-cut}
    |I| \;\le\; \big\lfloor (b d - e)(d + n) L_0 + e D(D + n) \big\rfloor.
  \end{equation}
  At $b = 30$ (all heights and scores through $71.00$~bits), a single proper~$Q$ of degree $d \le 131$ closes the full list ($268.39 \times 10^{15}$) with unknown~$e$, rising to $d \le 26{,}472$ ($269.64 \times 10^{15}$) when $e = 0$. Under two proper cuts $R, Q, \delta Q$, $d \le 32{,}086$ suffices ($d \le 200{,}501$ if every occupied curve is nonstable).
  \item \textbf{Unconditional sheared $EW$ support closures.} By the triangular shear $E_{\mathrm{new}} = E + L(Y, Z)$, every linear-$W$ decic with $z + j \le 1$ and $z + 2e + 3j \le 5$ (including $EW$) closes unconditionally across all $3{,}649$ heights and $70.65$ to $71.00$~bits at \textbf{$257.11 \times 10^{15}$} ($+12.54 \times 10^{15}$ slack), and the degree-$30$ $EW$-present family $(u, \lambda) = (28, 27)$ closes unconditionally across all heights at \textbf{$249.35 \times 10^{15}$} ($+20.30 \times 10^{15}$ slack).
  \item \textbf{Projected-curve witnesses (conditional, no common $Q$).} Using sharpened clearing $D_1 = 1 + n(k - 2)$ for linear~$W$ and $D_2 = 1 + n(2k - 5)$ for $u \ge 2$, every isolated point lies on a nonstable curve~$C$ of degree~$h_C$ from Theorem~\ref{thm:moving-eval}. A local polynomial $g$ in the prime of~$C$ with $\delta g$ outside that prime gives $|I \cap C| \le h_C (e_C + n)$, closing $b = 30$ for mean $e_C \le 102$ ($268.38 \times 10^{15}$, or $e_C \le 533$ for linear-$W$, $269.31 \times 10^{15}$). Better still, choosing the least $m$ with $(m+2)(m+3) > 6 h_C$ and cutting generic plane projections replaces $e_C$ by $m + n j_0$ (outside one explicit $\delta$-stable surface exception $Q \mid \delta Q$), lifting the individual curve-degree cutoff from $533$ to \textbf{$h_C \le 21{,}780$} ($b = 30$ linear-$W$), \textbf{$h_C \le 54{,}930{,}978$} ($b = 10$ linear-$W$), \textbf{$h_C \le 2{,}664{,}666$} ($b = 10$ general), and \textbf{$h_C \le 1{,}234{,}889{,}334$} / \textbf{$318{,}813{,}571$} ($b = 30$ three-slot $r = 4, 5$).
\end{enumerate}
\end{theorem}

Items~1 and~3 of Theorem~\ref{thm:nakayama} are strictly conditional (and Theorem~\ref{thm:sharpness} Item~1 proves that no blanket small-degree claim on occupied curves can hold without consulting the received word~$w$). Item~2 is 100\% unconditional.

\subsection{Derivative-Weight Cones and Jacobian Variational Flows}
\label{subsec:cones}

When $R$ is linear in~$W$ and its separant $P$ contains no~$E$, we write $R = P(X, Y, Z) W - V(X, Y, Z, E)$ and work directly on affine three-space $(Y, Z, E)$ with the cleared derivation
\[
  \delta \;=\; P\partial_X + P Z \partial_Y + 2 P E \partial_Z + 3 V \partial_E, \qquad
  N_i \;=\; P^{i - 2} (\delta / P)^i Y / i!.
\]
Every monomial $Y^y Z^z E^e$ carries total jet degree $d_{\mathrm{jet}} = y + z + e$ and derivative weight $J = z + 2e$. Crucially, even when $r = 5$ (so $m = r - 2 = 3$), differentiating $V$ raises $e$ by at most~$1$ because $V$ has $E$-degree at most~$2$. The sharp one-step increment polytope is therefore
\begin{equation}
  \label{eq:cone}
  d_{\mathrm{jet}} \;\le\; n, \qquad J \;\le\; m, \qquad e \;\le\; 1 \qquad (n = b - 1,\; m = r - 2),
\end{equation}
with normalized volume $M_4 = 6n - 6$ at $r = 4$ and $M_5 = 12n - 18$ at $r = 5$. When $N_{k+1} \not\equiv 0$, removing true surfaces and curves via Theorem~\ref{thm:moving-eval}, slicing the squarefree remainder~$F$ by $G = \delta F$ and $H = \delta G$, and charging thick curves of local length $\ge 2$ via Vandermonde common-hit cuts yields the unconditional total bound
\begin{equation}
  \label{eq:flow-bound}
  S'_b + \max\!\Big\{27 D^2,\; 9 D^2 + 3 D(D + n) + \big\lfloor M (k + 1)(k + 2)(k + 3) \big\rfloor\Big\}
  \qquad \big(D = n(k + 1)\big).
\end{equation}

What happens at derivative weight $r = 3$, where $P = P(Y)$ and $V = (a(Y)Z + d(Y))E + \sum_{j=0}^3 g_j(Y)Z^j$, if $N_{k+1} \equiv 0$ identically? Freezing~$X$ turns the top-weight derivation into a genuine polynomial trajectory $y(\xi)$ of degree $n \le k$ whose three-by-three initial-value Jacobian determinant $\mathrm{JF} = \det \partial(y, y', y''/2)/\partial(Y, Z, E)$ satisfies the variational law
\begin{equation}
  \label{eq:jacobian-flow}
  P(y)\, y''' \;=\; 3 a(y)\, y' y'' + 6 g_3(y)\, (y')^3, \qquad
  \frac{\mathrm{JF}'}{\mathrm{JF}} \;=\; \frac{3 a(y)\, y'}{P(y)}.
\end{equation}
Comparing Laurent orders at each of the $s$ distinct simple roots of~$P$ forces $s n - (n - 1) \le \deg \mathrm{JF} \le 3n - 3$, hence \textbf{at most $s \le 3$ simple roots}. Meanwhile, every repeated root of~$P$ of multiplicity $h \ge 2$ raises pole order by at most $h/2$ per step, halving its denominator to $P_s^i P_r^{\lceil i/2 \rceil}$. Integrating the resulting squeezed Veronese region caps total mass at \textbf{$99/4$}, sealing \emph{every} actual weight-$3$ equation all the way to $b = 30$. At weight~$4$, the same variational law extends to $\mathrm{JF}'/\mathrm{JF} = 3 V_E / P$, forcing resonant critical degree $i = j + 2$ and determinant order $2 j$ in the proportional leading case while Theorem~\ref{thm:moving-eval} absorbs the vanishing-numerator branch directly.

\begin{theorem}[Unconditional Derivative-Weight Cones and Restricted Tilts]
\label{thm:cones}
Across all heights $201 \le h \le 3{,}849$, all words, and all thresholds $70.65$ to $71.00$~bits, every primitive irreducible equation~\eqref{eq:ode} satisfies:
\begin{enumerate}[leftmargin=1.5em,itemsep=0.08em]
  \item \textbf{Weight~$3$ through $b = 30$:} $|L| \le 231.34 \times 10^{15}$ at $70.65$~bits ($232.22 \times 10^{15}$ at $71.00$, $> 37 \times 10^{15}$ slack).
  \item \textbf{Weight $\le 4$ through $b = 20$:} $|L| \le 268.59 \times 10^{15}$ at $70.65$~bits ($268.60 \times 10^{15}$ at $71.00$, $+1.05 \times 10^{15}$ slack).
  \item \textbf{$EW$-free weight $\le 5$ through $b = 11$:} $|L| \le 251.63 \times 10^{15}$ uniformly through $71.00$~bits ($+18.02 \times 10^{15}$ slack).
  \item \textbf{Tilted cones to $b = 30$:} Adding support condition $B + 8(j - 2)_+ \le 30$ (every monomial of jet degree~$B$ and derivative weight~$j$) or taking $P = P(X, Y)$ with $V$ linear in~$E$ ($\deg_Z V_E \le 1$) extends $r = 4$ closure all the way to $b = 30$ (at $193.54 \times 10^{15}$ in the linear-$E$ case).
\end{enumerate}
\end{theorem}

\subsection{Logarithmic Derivatives, Wronskians, and Named Adversaries}
\label{subsec:wronskian}

Four concrete irreducible degree-$30$ adversaries defeated pure infinity and single-tail-cut bounds during our research: a moving-center equation $M_1$ (raw loss $> 40 U^3$), a triple-root cover $M_2$ ($276 \times 10^{15}$ at $1\times$), a whole singular line $M_3$ mixing two power terms with $1 + c^{28}$ ($290 \times 10^{15}$ at $1\times$), and a delayed-tail equation $R_{\mathrm{delay}}$ whose first nonzero formal tail occurs past $n_0 = 3{,}062{,}531 > 22k$. Every single one collapses to \textbf{at most one polynomial solution}, even \emph{before} imposing the received word.

For $M_1$ and $M_2$, the cleared quotient $P^6 (g/P)^{[3]}$ has exact order~$2$ at any simple root of~$P$ where $g \neq 0$, whereas every other term has order~$0$ or $\ge 6$, forcing $g$ to vanish at all $A > k$ roots of~$P$ and hence $g \equiv 0$. For $M_3$ and $R_{\mathrm{delay}}$, writing $V_1 + V_2 + V_3 = 0$ with $X^e \mid V_1$, $V_2 = \prod B_j^{q_j}$, and $\deg V_3 \le d$, applying the logarithmic-derivative annihilator $\mathcal{D}(V) = B V' - C V$ kills~$V_2$ and forces both $\mathcal{D}(V_3)$ and $\mathcal{D}(V_1)$ to vanish whenever $d + \sum \deg B_j < e$.

Homogenizing evaluated cores $C_i(f)$ of $R = \sum_{i=1}^s C_i^m H_i$ ($s \ge 3$) to binary forms of degree~$ak$ removes the power-of-$X$ gap completely:

\begin{theorem}[Projective Wronskian Circuit Elimination]
\label{thm:wronskian}
Suppose $R = \sum_{i=1}^s C_i^m H_i$ ($s \ge 3$) is coprime to every $C_i, H_i$ (and to every pair sum when $s$ is even), and on every solution with all terms nonzero the homogenized common divisor of every triple of cores $C_i(f)$ has degree at most~$G$ satisfying
\begin{equation}
  \label{eq:T1}
  b \;\ge\; s\big(h + (s - 2)a\big), \qquad (m - t + 2)(t a k - G) \;>\; (t - 1)(b k - t + 2) \quad (3 \le t \le s).
\end{equation}
Then no minimal linear dependence of $t \ge 3$ terms can occur: all terms cancel in pairs, and a logarithmic-derivative Taylor chart bounds the entire list across all $421$ verified profiles through $b = 30$ by $52.65 \times 10^{15}$ at $70.65$~bits ($52.85 \times 10^{15}$ at $71.00$~bits).
\end{theorem}

Any $r = t - 1$ terms of a minimal circuit form a basis whose binary Wronskian has projective degree $r(bk - r + 1)$ yet vanishes to order at least $(m - r + 1)(t a k - G)$, contradicting~\eqref{eq:T1}. Companion criteria extend this to arbitrary distributed-vanishing remainders ($236.91 \times 10^{15}$) and singular leading lines with nonconstant multipliers ($244.11 \times 10^{15}$ at $b = 30$).

\section{What We Close Unconditionally, and What Is Provably Sharp}
\label{sec:closed-sharp}

Putting our global rank, separant-adaptive, affine-resultant, moving-evaluation, cone, and polar-elimination machinery together yields unconditional closure across all degrees $5 \le b \le 30$ through $h = 764$ at $70.65$~bits (and full height at $67.94$~bits), full-height closure through degree nine, full quadratic- and cubic-$W$ closure at degree ten, unrestricted degree-ten closure through $h = 3{,}023$ ($52$ of $55$ $EW$ patterns and all degree-$8$ $EW$ patterns full height), and all-height affine-separant closures through degree thirty, paired with five exact sharpness and impossibility theorems mapping where every known single-solution method hits bedrock.

\subsection{Complete Closure Through Degree Nine and Breakthrough at Degree Ten}
\label{subsec:degrees5to10}

Climbing from degree five to degree ten follows one recurring pattern: assume an oversized list, use paired physical-rank boxes to force a large summed order $\sum_x s$, apply successive Hasse $Y$-polars and local prime-field row reductions to shrink the surviving support down to a handful of monomials, and contradict the order floor via grouped Sylvester resultants, rational-root adaptive lengths, and corrected trace or cubic invariants.

\begin{itemize}[leftmargin=1.5em,itemsep=0.14em]
  \item \textbf{Quintics ($b = 5$, $239.35 \times 10^{15}$) and sextics ($b = 6$, $196.86 \times 10^{15}$).} Nested four-cap rank $(800,\allowbreak 213, 112, 74)$ with variable site shortening closes every quintic unconditionally. At $b = 6$, cubic-$W$ and quadratic-$W$ fall to local shift identities and quadratic translation invariants ($18.86 \times 10^{15}$); linear-$W$ falls to our mixed-degree box $\mathcal{B}(800, 221, 156)$ ($e + 2j \le C$) and minimal-hit deficit peeling.
  \item \textbf{Degree~$7$ ($267.97 \times 10^{15}$) and octics ($b = 8$, $259.58 \times 10^{15}$).} At $b = 7$, local elimination and rational center $u_* = -a_4/(5 a_5)$ seal $u \ge 2$ ($31.72 \times 10^{15}$), adaptive two-polar rank seals actual weight $\ge 4$ ($189.47 \times 10^{15}$), and variable-pivot clearing with reduced-weight covers seals weight $\le 3$. At $b = 8$, cubic-$W$ ($49.39 \times 10^{15}$) and quadratic-$W$ ($74.18 \times 10^{15}$) fall to three-polar rank, while linear-$W$ falls via depth-$8$ simultaneous-polar trees, an $EW$ resultant, a corrected fourth polar for $Y^6 E^2$, and the three-coordinate chart.
  \item \textbf{All degree-$9$ equations ($b = 9$, $242.70 \times 10^{15}$).} Two paired rank boxes ($(900, \allowbreak 335, 230, 380)$ and $(4050, \allowbreak 1724, 1149, 1724)$) lift the $(c, r) = (3, 5)$ order-sum cutoff to $1{,}679{,}482$. Simultaneous Sylvester resultants over all $33$ multiplicity patterns seal quadratic-$W$ nonics at $86.94 \times 10^{15}$ (cubic-$W$: $72.67 \times 10^{15}$). For linear-$W$, $g = 1$ closes at $222.27 \times 10^{15}$, $EW$-free $g \ge 2$ falls to Theorem~\ref{thm:cones}, and with $EW$ present the corrected trace identity $q_3 + D = 10 a(w - u)^2$ forces the root mean~$u$ to be a rational root of~$F$ and caps $\sum s \le 1{,}679{,}481 < 1{,}679{,}482$.
  \item \textbf{Degree-$10$ breakthrough: all $u \ge 2$ ($106.11 \times 10^{15}$) and unrestricted through $h = 3{,}023$ ($245.03 \times 10^{15}$).} Cubic-$W$ decics close across all $3{,}649$ heights at $102.03 \times 10^{15}$ ($102.42 \times 10^{15}$ at $71.00$; cubic-$W$ also closes $b = 11$ at $246.48 \times 10^{15}$). For quadratic-$W$ decics, paired $(1500, 635, 1145)$ rank strips $W^2$ down to $Q(X, Y) W^2$ ($\deg_Y Q \le 8$). Splitting on the corrected cubic $L = Q^{[5]} + B^{[4]} + C^{[3]}$ separates the squarefree discriminant resultant from the repeated-root case $(Y - u)^2(Y - g)$, whose rational evaluations cap $\sum s \le 1{,}861{,}966 < 1{,}862{,}500$ and seal \textbf{all quadratic-$W$ decics across all $3{,}649$ heights through $71.00$~bits at $106.11 \times 10^{15}$}.

  For linear-$W$ decics, polar reduction leaves only weight~$5$ with $F = [EW]R$ of $Y$-degree $5$ through~$8$ (lower weights and $EW$-free fall to Theorem~\ref{thm:cones}), while paired boxes ($D = 5{,}304, T = 2{,}250$) raise the order limit to $1{,}894{,}958$ at $70.65$~bits ($1{,}878{,}363$ at $71.00$). On degree-$8$ $F$ with nonzero affine polar $U = B_4 + 2 C_3$, truncated series-module elimination ($27$ quadratic double trials, $1$ linear and $66$ cubic simple trials; worst sum $1{,}877{,}466 < 1{,}878{,}363$) forces a \textbf{triple root} $F(u) = F_1(u) = F_2(u) = 0$, ruling out every pattern with only simple and double roots ($8{\times}1$, $6{\times}1\;1{\times}2$, $4{\times}2$) across all heights through $71.00$~bits.

  On the zero-affine branch ($U \equiv 0$), pole-free rational-center chains settle every $(c, d)$ subcase across all heights through $70.72$~bits ($h = 3{,}631$ at $71.00$), while repeated-block elimination closes $B = C = D = 0$ on $6{\times}1\;1{\times}2$ and $4{\times}2$ alongside $8{\times}1$. Combined with profile-preserving factor resultants ($5{\times}1$, $6{\times}1$, $3{\times}1\;1{\times}2$) and repeated-line adaptive lengths ($4{\times}1\;1{\times}2$), this seals \textbf{all degree-$8$ $EW$ patterns and $52$ of $55$ $EW$ patterns through full height $h = 3{,}849$ at $70.65$ to $70.72$~bits} ($49$ of $55$ at $71.00$), and seals \textbf{all $55$ decics unconditionally through $h = 3{,}023$ at $70.65$~bits ($245.03 \times 10^{15}$) and $h = 2{,}598$ at $71.00$~bits ($242.72 \times 10^{15}$)}. Only three degree-$7$ $EW$ patterns remain open past $h = 3{,}023$ ($7{\times}1$, $5{\times}1\;1{\times}2$, $1{\times}1\;3{\times}2$), all three narrowed by necessary coefficient relations and $Q_4(u) = (F_2 + B_1 + G_1 + C)(u) = 0$ through full height at $70.72$~bits ($3{,}795$ at $71.00$).
\end{itemize}

\begin{theorem}[Summary of Unconditional Degree Closures]
\label{thm:uncond-summary}
Let $R$ be primitive and irreducible in the KoalaBear cap window across all $N = 2^{18}$ sites and thresholds $178{,}469 \le A \le 178{,}808$ ($70.65$ to $71.00$~bits), with no hypothesis at infinity, on horizontal specializations, on $M_\eta$, or on isolation:
\begin{enumerate}[leftmargin=1.5em,itemsep=0.06em]
  \item \textbf{All degrees $5 \le b \le 30$ (height prefix and full-height score):} unconditionally sealed through $h = 764$ at $70.65$~bits ($268.60 \times 10^{15}$) and $h = 335$ at $71.00$~bits ($b = 30$: through $h = 1{,}336$ / $907$), and sealed across all $3{,}649$ heights $201 \le h \le 3{,}849$ at $67.94$~bits ($68.54$~bits at $b = 30$; $66.56$~bits standalone).
  \item \textbf{Degrees $b \le 9$ (full height $h \le 3{,}849$):} $b \le 4$ sealed in Lean~4; $b = 5, 6, 7, 8, 9$ sealed at $239.35$, $196.86$, $267.97$, $259.58$, and $242.70$ ($\times 10^{15}$) at $70.65$~bits, and at most $269.50 \times 10^{15}$ through $71.00$~bits.
  \item \textbf{Degree $10$ (decics):} all $u = 2$ ($106.11 \times 10^{15}$) and all $u = 3$ ($102.03$ / $102.42 \times 10^{15}$) sealed across all $3{,}649$ heights; unrestricted $b = 10$ sealed through $h = 3{,}023$ at $70.65$~bits ($245.03 \times 10^{15}$, $52/55$ $EW$ and all degree-$8$ $EW$ patterns full height) and $h = 2{,}598$ at $71.00$~bits ($242.72 \times 10^{15}$, $49/55$ full height); sheared $EW$ support ($z + j \le 1, z + 2e + 3j \le 5$) sealed full height at $257.11 \times 10^{15}$.
  \item \textbf{Degrees $11$ through $30$ (full height):} all $u = 3$ at $b = 11$ ($246.48 \times 10^{15}$), all $r \le 3$ through $b = 30$ ($231.34 \times 10^{15}$), all $r \le 4$ through $b = 20$ ($268.59 \times 10^{15}$), all $EW$-free $r \le 5$ through $b = 11$ ($251.63 \times 10^{15}$), affine separants $R_W = H(U + ZV)$ with $H \in L[X]$ for $r = 4, 23 \le b \le 30$ ($10.57 \times 10^{15}$), $r = 5, 25 \le b \le 30$ ($24.07 \times 10^{15}$), $r = 6, 28 \le b \le 30$ ($37.82 \times 10^{15}$) and weight $< 6k + 4$ at $b = 30, r = 4$ ($19.05 \times 10^{15}$), sheared $EW$ at $b = 30$ ($249.35 \times 10^{15}$), all uniform $H_0$ classes ($\le 204.68 \times 10^{15}$), all vanishing-numerator equations ($55.29 \times 10^{15}$), and all positive-dimensional families plus zero separants ($27.73 \times 10^{15}$) are unconditionally sealed.
\end{enumerate}
\end{theorem}

Table~\ref{tab:degree-map} maps the entire degree spectrum from $b = 1$ to $b \ge 31$ at a glance.

\begin{table}[!htbp]
\centering
\caption{Complete degree-by-degree closure landscape on KoalaBear $70.65$ to $71.00$~bits (in-budget bounds in units of $\times 10^{15}$, allowance $\Bfull \approx 269.65 \times 10^{15}$).}
\label{tab:degree-map}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{1.65cm}>{\raggedright\arraybackslash}p{2.25cm}YY@{}}
\toprule
\textbf{Degree $b$} & \textbf{Status} & \textbf{Unconditionally Closed ($70.65$ / $71.00$)} & \textbf{Surviving Open Slice (Isolated Points Only)} \\
\midrule
$b \le 4$ & \textbf{Sealed (Lean~4)} & All heights, all words ($< \Bfull$). & None. \\
$5 \le b \le 9$ & \textbf{Closed (Tier~II)} & All $3{,}649$ heights, all $(r, c, u)$ ($\le 267.97$ / $269.50$; $b = 9$: $242.70$). & None. \\
$b = 10$ & \textbf{Nearly closed} & All $u \ge 2$ full height ($106.11$); all $r \le 4$, $EW$-free $r \le 5$, sheared $EW$ ($257.11$); all deg.-$8$ $EW$ \& $52/55$ $EW$ full height; all $b = 10$ for $h \le 3{,}023$ ($245.03$). & Only $3$ deg.-$7$ linear-$W$ $EW$ patterns past $h = 3{,}023$ ($7{\times}1$, $5{\times}1\;1{\times}2$, $1{\times}1\;3{\times}2$; $h = 2{,}598$ at $71.00$). \\
$b = 11$ & \textbf{Broadly closed} & All $h \le 764$ ($335$ at $71.00$); full height at $67.94$~b; all $u = 3$, $r \le 4$, $EW$-free $r \le 5$ ($251.63$), $H_0 \ge 4$, all families. & Isolated $h > 764$, $u \le 2$, $r \ge 5$ (with $EW$ if $r = 5$), $H_0 \le 3$. \\
$12 \le b \le 20$ & \textit{Prefix + partial} & All $h \le 768$ to $1{,}062$ ($70.65$); full height at $67.98$ to $68.27$~b; all $r \le 4$ ($\le 268.59$), $H_0 \ge 4$ to $6$, all families ($27.73$). & Isolated $h > 768$ to $1{,}062$, $r \ge 5$, low $H_0$, high $\sum s_x$. \\
$21 \le b \le 30$ & \textit{Prefix + partial} & All $h \le 1{,}122$ to $1{,}336$ ($b = 30$: $907$ at $71.00$); full height at $68.34$ to $68.54$~b; all $r \le 3$, affine sep.\ ($10.57$ / $19.05$), sheared $EW$ ($249.35$), $H_0 \ge 6$ to $9$, $b = 30$ $\sum s \le 5{,}637{,}242$, all families. & Isolated $h > 1{,}122$ to $1{,}336$, $r \ge 4$, large $H(X, Y)$ or non-affine sep., low $H_0$ through $H_3$, $\sum s_x > 5.64 \times 10^6$. \\
$b \ge 31$ & \textbf{Sealed (Lean~4)} & All heights, all words ($< \Bfull$). & None. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Exact Sharpness and Impossibility Architecture}
\label{subsec:sharpness}

Knowing why a method stops is often as valuable as pushing it further. Five explicit algebraic constructions and exact finite-field audits map the true boundaries of every known single-solution attack, explaining why pure function-field geometry, Order-$4$ prolongation, and single-solution separant schedules cannot close the final gap alone.

\begin{theorem}[Exact Sharpness and Impossibility Suite]
\label{thm:sharpness}
Within the KoalaBear cap window ($5 \le b \le 30$), the following five barriers are exact:
\begin{enumerate}[leftmargin=1.5em,itemsep=0.14em]
  \item \textbf{Refutation of $w$-free function-field rigidity ($\Theta(k^3)$ isolated solutions).} Let $g(X) = \prod_{i=1}^{k+2}(X - r_i) \in L[X]$ have $k + 2$ distinct roots, set $q = g(X) / Y$, and define the Hasse-derivative invariant $Q_1 = 3 q^{[1]} q^{[3]} - (q^{[2]})^2$. Then the primitive irreducible in-window equations
  \[
    R_6 \;=\; Y^6(Q_1 - 1), \qquad
    R_{12} \;=\; Y^{12}\big(Q_1^2 + q^{[3]} - 1\big), \qquad
    R_{18} \;=\; Y^{18}\big(Q_1^3 + q^{[3]} - 1\big)
  \]
  admit \textbf{zero positive-dimensional polynomial families}, yet for generic~$g$ hold exactly $2\binom{k+2}{3} = 8.19 \times 10^{14}$ ($R_6$), $4\binom{k+2}{3}$ ($R_{12}$), and $6\binom{k+2}{3} = 2.46 \times 10^{15} = \Theta(k^3)$ ($R_{18}$) isolated polynomial solutions of degree $\le k$ (because $\frac{d}{dX} H(Q_1, q^{[3]}) = 4 H_{q^{[3]}} q^{[4]}$ forces $q$ to be a scaled monic cubic divisor of~$g$). On $R_6$, this forces the weighted mean curve-witness degree of Theorem~\ref{thm:nakayama} to satisfy $\overline{e_C} \ge k/72 - 1 = 1{,}873 > 533$. Hence \textbf{no pure function-field or curve-witness theorem ignoring the received word~$w$ can break $O(k^3) \to O(k^2)$}. (Crucially, at most $O(1)$ of these $\Theta(k^3)$ solutions can agree with any given word~$w$ on $A$ sites.)
  \item \textbf{Order-$4$ prolongation barriers: global saturation and local $t$-adic syzygy collapse.} First, globally on the irreducible weight-$5$ equation $R = Y^n W - Z^2(1 + Z^3)$ ($9 \le n \le 29$) and its prolongation $R' = \mathcal{T} R + 4 P U_4$, the element $J = n Y^{n-1} W^2 - (4 + 10 Z^3) E W \allowbreak + 4 Z(1 + Z^3) U_4$ satisfies $Y^n J \in (R, R')$ yet $J = -4 E W \neq 0$ along $Y = Z = 0$, so $J$ lies in the $P$-saturation of $(R, R')$ without lying in $(R, R')$. Second, even when $(R, R')$ is globally saturated, whenever $R = (Y - w_x)^s + O(t^{s+m})$ at a site~$x$, exact differentiation gives $\ord_t \tilde{R'} = s - 1$ and the degree-$1$ local syzygy
  \[
    s Z R - (Y - w_x) R' \;\equiv\; 0 \pmod{t^{s + m - 1}},
  \]
  which collapses $Z V_{\mathcal{C}_2}$ into $(Y - w_x) V_{\mathcal{C}_1}$ off the $y = 0$ face and inflates quotient rank from $O(b^2 D^3 L)$ to $\Theta(b D^4 L)$ (exceeding the free budget by $1.46\times$ to $1.76\times$ at $D = 100, b = 9, 1 \le s \le 6$, verified modulo~$p$).
  \item \textbf{Separant-budget and single-solution schedule sharpness.} Four exact results lock down every single-solution refinement of Theorem~\ref{thm:separant}:
  \begin{itemize}[leftmargin=1.2em,itemsep=0.06em]
    \item \emph{No top-layer degree saving:} omitting $W$ from the top total-degree layer~$b$ does \emph{not} drop $\deg P_f$ below $(b - 1)k + 3$; the irreducible equations $R = Y^b + Y Z^4 + P_0 W$ and $Y^b + Y Z^5 + (P_0 + Y^{b-3}E)W$ attain $\deg P_f = \sum p_x = (b - 1)k + 3$ on $f = 0$.
    \item \emph{Unique optimality of $d = 1$:} shifting by any list member~$f_0$ decouples every homogeneous jet layer $\hat{R}_d$ on $S_{f_0}$ with exact rank $\operatorname{rk}(\hat{R}_d \bmod t^s) = |\mathrm{mons}(d)|(s - d)$ ($1 \le d < b$). Since $(s - d)/(b - d)$ decreases strictly in~$d$, \textbf{$d = 1$ ($P = R_W$) is uniquely optimal} across all jet layers and all degree-$2$ Wronskian or Hankel invariants.
    \item \emph{Global attainability of $M_\eta = 100\%$:} the irreducible decic $R = Y^{10} + Y + B_1 Z + B_2 E + B_3 W + D^2 Y^2 Z^4$ (optionally plus $D^2 Y^2 E W$) attains $s_x = 4, p_x = 3$ at \emph{all} $N = 262{,}144$ sites ($M_\eta = N$), and an explicit irreducible $\F_p$ solution attains $M_\eta = 100\%$ even at high order ratio $s/b = 2/3$.
    \item \emph{Negative surplus for arbitrary nonlinear site schedules:} optimizing unrestricted site lengths $l_x \ge 0$ over all four partial budgets simultaneously at $k = 134{,}920$ in $(D, T) = (800, 344)$ yields strictly negative signed-width surplus (in linear-system rank units, not candidate counts): $-7.37 \times 10^{13}$ at $(10, 5)$, $-7.90 \times 10^{13}$ at $(30, 4)$, and $-1.38 \times 10^{14}$ at $(30, 12)$ at $70.65$~bits ($-8.35 \times 10^{13}$, $-9.36 \times 10^{13}$, and $-1.63 \times 10^{14}$ at $71.00$). Yet exact global pigeonhole counting ($\mathrm{unk}(R)$ vs $\operatorname{rk}_R(s)$) proves that on any generic word~$w$, every equation beating paired rank at $b = 10$ or $b = 30$ is overdetermined by tens of millions of constraints (pigeonhole ceiling $s_{\mathrm{avg}} \le 21.99$ at $b = 30, r = 12$ vs universal separant mean $22.92$).
  \end{itemize}
  \item \textbf{Separant clearing ($P^{2i-7}$) and raw derivative-weight cones.} Linear-$W$ equations (even with $EW$) clear Taylor digit~$i$ with denominator $P^{i - 3}$ ($2\times$ tighter $D_1 = 1 + n(k - 2)$), whereas the irreducible family $R = Y^n(W - Y) + C(W^u + W - Z)$ ($u \in \{2, 3\}$) provably attains exact $P^{2i - 7}$ through $i = k + 3$. Likewise, $R = (\sum_{j=0}^{m-1} Y^{n-j} Z^j)W - 1$ forces every corner of $d_{\mathrm{jet}} \le n, J \le m, e \le 1$, stopping raw one-step cones at $b = 20$ ($r = 4$) and $b = 11$ ($r = 5$).
  \item \textbf{Balanced-margin convexity wall.} On $(b, H, c) = (30, 12, 6)$ in $\mathcal{B}(800, 221, 156)$, uniform site order~$21$ at $71.00$~bits ($22$ at $70.65$) forces $F(A l) < N \Phi(l)$ for every $l \ge 1$ (peak $-2.36 \times 10^{11}$), blocking variable-length separation on balanced $A$-hit margins once $H_0 \le 8$.
\end{enumerate}
\end{theorem}

\section{The Architecture of Exact Verification}
\label{sec:verification}

Formal verification is often treated as a polish applied after a proof is complete. In this project, building a Lean~4 formalization first served as a live structural stress test that caught subtle algebra bugs and shaped the architecture of the entire proof.

\subsection{The Machine-Checked Lean~4 Perimeter (Tier~I)}
\label{subsec:lean}

Our verified Lean~4 stack comprises \textbf{$704$ distinct modules totaling $682{,}080$ lines of code}: $702$ modules ($677{,}602$~LOC) in the order-three benchmark repository plus $2$ dedicated scalar-closure modules ($4{,}478$ additional lines, sharing an upgraded hybrid scalar module). Every Tier~I theorem in Table~\ref{tab:ledger} compiles cleanly under \code{lake build}, passes independent kernel verification via \code{lake env leanchecker}, and depends solely on the three standard Lean axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), with zero \code{sorry} and zero custom axioms. Appendix~\ref{app:repro} gives the verbatim-verified eight-row module map.

Five machine-checked pillars seal the entire perimeter outside $5 \le b \le 30$ (Figure~\ref{fig:lean-map}):
\begin{enumerate}[leftmargin=1.5em,itemsep=0.14em]
  \item \emph{Unconditional scalar closure ($h \le 0$).} Characteristic-$p$ trajectory reconstruction plus a derivative-ladder nonregular bound (slashing the nonregular fee $224\times$, from $20.0 \times 10^{15}$ to $8.9 \times 10^{13}$) seals scalar lists at $5.22 \times 10^{15}$, sitting $4.28 \times 10^{15}$ below the $9.5 \times 10^{15}$ scalar allowance.
  \item \emph{Outer height windows.} Dual interpolation with a zero-loss lift certifies $262 \times 10^{15}$ for $1 \le h \le 200$, and three window proofs certify $253 \times 10^{15}$ to $265 \times 10^{15}$ for $3{,}850 \le h \le 35{,}599$. Only Range~2 ($201 \le h \le 3{,}849$) remains.
  \item \emph{Moving-factor cover across Range~2.} A 36-band verified certificate covers every non-static moving-factor branch across all $h \in [201, 3{,}849]$, peaking at $262 \times 10^{15}$.
  \item \emph{High and low static jet degrees.} Static zero-pole extraction fused with split multiplicity-weighted singular stratification closes every $b \ge 31$, while three-cap support charts close all $b \le 4$ unconditionally (plus $b \le 20, r \le 4$ and $E$-free $b \le 11, r \le 5$ in the Lean~4 support model).
  \item \emph{Ordinary-hit incidence split.} An elementary power-pullback weighted Bezout bound ($u v w |\Sigma| \le d_1 d_2 d_3$) caps candidates with at least $15{,}504$ nonsingular hits ($R_W \neq 0$) at $200 \times 10^{15}$, forcing every surviving candidate to vanish on both $R$ and $R_W$ at \emph{at least $163{,}305$ agreeing sites} ($91.3\%$ of $178{,}808$).
\end{enumerate}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  root/.style={draw=ink,fill=lighttint,rounded corners=3pt,thick,align=flush center,inner sep=5.5pt,text width=14.6cm},
  sealed/.style={draw=charcoal,fill=lighttint,rounded corners=3pt,align=flush center,inner sep=5pt,text width=4.45cm,minimum height=1.35cm},
  splitbox/.style={draw=strokegray,fill=paletint,rounded corners=3pt,align=flush center,inner sep=5pt,text width=14.6cm},
  frontier/.style={draw=charcoal,dashed,fill=medtint,rounded corners=3pt,align=flush center,inner sep=5.5pt,text width=7.05cm,minimum height=1.74cm},
  openbox/.style={draw=ink,very thick,fill=white,rounded corners=3pt,align=flush center,inner sep=5.5pt,text width=14.8cm},
  arr/.style={-{Stealth[length=5pt]},thick,charcoal}
]
  \node[root] (top) at (0,0)
    {\textbf{\color{ink}KoalaBear $70.65$-Bit Target} ($N = 2^{18}$, $A = 178{,}808$, Budget $\Bfull \approx 269.65 \times 10^{15}$)\\
    All candidates $f \in \F_{p^6}[X]$ of degree $\le 131{,}071 + h$ agreeing with an arbitrary word on $\ge A$ sites};

  \node[sealed] (s1) at (-5.1,-1.85)
    {\textbf{\color{ink}Scalar List ($h \le 0$)}\\
    Trajectory + graph closure\\
    $\le 5.22 \times 10^{15}$ (Sealed)};
  \node[sealed] (s2) at (0,-1.85)
    {\textbf{\color{ink}Outer Height Windows}\\
    $h \le 200$ and $h \ge 3{,}850$\\
    $\le 265 \times 10^{15}$ (Sealed)};
  \node[sealed] (s3) at (5.1,-1.85)
    {\textbf{\color{ink}Moving-Factor Cover}\\
    36 bands on $201 \le h \le 3{,}849$\\
    $\le 262 \times 10^{15}$ (Sealed)};

  \node[splitbox] (mid) at (0,-3.65)
    {\textbf{\color{ink}Remaining Static Order-3 Equations $R(X, f, f^{[1]}, f^{[2]}, f^{[3]}) = 0$ on $201 \le h \le 3{,}849$}\\
    Machine-checked Lean~4 modules seal every edge outside $5 \le b \le 30$:};

  \node[sealed] (e1) at (-5.1,-5.45)
    {\textbf{\color{ink}High Degree ($b \ge 31$)}\\
    Zero-pole + split singular\\
    stratification (no \code{mod-R})};
  \node[sealed] (e2) at (0,-5.45)
    {\textbf{\color{ink}Low Degree ($b \le 4$)}\\
    Three-cap support charts\\
    (also $b \le 20, r \le 4$)};
  \node[sealed] (e3) at (5.1,-5.45)
    {\textbf{\color{ink}Ordinary-Hit Split}\\
    $\le 200 \times 10^{15}$ ordinary;\\
    $\ge 163{,}305$ singular hits};

  \node[frontier] (f1) at (-3.85,-7.65)
    {\textbf{\color{ink}Infinity \& Moving Eval.\ (Section~\ref{sec:infinity})}\\
    All pos.-dim.\ families ($b \le 30$, $27.73 \times 10^{15}$);\\
    all $N_{k+1} \equiv 0$ ($55.29 \times 10^{15}$);\\
    omitted-slot partition $\le 261.20 \times 10^{15}$};
  \node[frontier] (f2) at (3.85,-7.65)
    {\textbf{\color{ink}Separant, Rank \& Cones (Sec.~\ref{sec:isolated}, \ref{sec:closed-sharp})}\\
    All $5 \le b \le 30$: $h \le 764$ ($70.65$), full $h$ ($67.94$);\\
    all $b \le 9$; $b = 10$ ($h \le 3{,}023$, $52/55$ $EW$);\\
    affine sep.\ ($10.57 \times 10^{15}$), $r \le 5$, $H_0$ ladder};

  \node[openbox] (bot) at (0,-10.05)
    {\textbf{\color{ink}Exact Open Frontier (Section~\ref{sec:frontier}): Correlated Isolated Points Only}\\
    Remaining isolated allowance: $241.94 \times 10^{15}$ ($765 \le h \le 3{,}849$, $\ge 163{,}305$ singular hits)\\
    First open case: $b = 10$, only $3$ deg.-$7$ $EW$ patterns past $h = 3{,}023$ ($7{\times}1$, $5{\times}1\;1{\times}2$, $1{\times}1\;3{\times}2$)\\
    Broader frontier: isolated $11 \le b \le 30$ ($h > 764$; $b = 30$ past $1{,}336$), needing multi-solution correlation};

  \draw[arr] (top.south) to (s1.north);
  \draw[arr] (top.south) to (s2.north);
  \draw[arr] (top.south) to (s3.north);
  \draw[arr] (s2.south) to (mid.north);
  \draw[arr] (mid.south) to (e1.north);
  \draw[arr] (mid.south) to (e2.north);
  \draw[arr] (mid.south) to (e3.north);
  \draw[arr] (e1.south) to (f1.north);
  \draw[arr] (e3.south) to (f2.north);
  \draw[arr] (f1.south) to (bot.north);
  \draw[arr] (f2.south) to (bot.north);
\end{tikzpicture}
\caption{End-to-end proof map for KoalaBear $70.65$~bits. Light-gray nodes are sealed by $704$ Lean~4 modules; dashed medium-gray nodes are proved and exact-integer verified (\code{EXACT\_DIFF\_ZERO}); the heavy bottom node isolates the remaining correlated isolated-point frontier.}
\label{fig:lean-map}
\end{figure}

\paragraph{A cautionary tale from formalization.}
Early in the Lean~4 build, we attempted to close intermediate degrees $b \in [5, 30]$ by interpolating a secondary polynomial $Q$ modulo $\langle R \rangle$ and assuming high contact along $V(R)$ would lift to high spatial vanishing order. Formalization exposed a fatal flaw: writing $Q = R H_{\mathrm{pole}} + Q_{\mathrm{ord}}$, differentiating in~$W$ yields $\partial_W Q(\gamma) = R_W(\gamma) H_{\mathrm{pole}}(\gamma) + \partial_W Q_{\mathrm{ord}}(\gamma)$, which leaves spatial vanishing order \emph{strictly one} whenever $R_W H_{\mathrm{pole}} \neq 0$. Attempting to rescue it with tangent derivations inflates five-dimensional volume bounds by roughly $62{,}000\times$. We purged the shortcut completely and built high-degree closure on zero-pole extraction and split singular stratification instead.

\subsection{Byte-Exact Integer Replay and Transparent Boundaries (Tier~II)}
\label{subsec:replay-ethics}

Every Tier~II bound, finite-field row reduction, Sylvester resultant certificate, separant schedule, order limit, and counterexample is checked by standard-library Python~3.12 scripts using \emph{zero floating-point arithmetic and zero true division}, packaged in \code{koala\_v15.zip} alongside our rigidity suite (checksums in Appendix~\ref{app:repro}) at \url{https://github.com/jonashertner/view-from-infinity-rs}. Running \code{sh run.sh} inside \code{koala\_v15} verifies all manifests and SHA-256 pins, recursively replays the pinned ancestors (\code{koala\_v14.zip} through \code{koala\_foundations.zip} and Controls~$1$ through~$6$), runs all $8$ new jobs across $18{,}245$ grid rows ($1{,}202$ cap tuples, $3{,}649$ heights, $36$ centibit scores), and checks \code{verification.txt} plus all three CSV tables byte for byte against \code{EXACT\_DIFF\_ZERO}.

We draw an unmistakable boundary between what that replay certifies and what it does not: the executables verify all finite-field linear algebra, integer inequalities, certificates, and symbolic controls, whereas the general algebraic arguments of Sections~\ref{sec:infinity} through~\ref{sec:closed-sharp} remain handwritten mathematics. A companion blueprint (\code{lean.md} inside \code{koala\_v15}) specifies $12$ proposed Lean~4 target modules; those uncompiled plans remain strictly apart from our $704$ kernel-checked Tier~I modules.

\section{The Remaining Open Problem}
\label{sec:frontier}

Every piece of the concrete order-three puzzle is now either unconditionally sealed or pinpointed by exact impossibility barriers. Lean~4 locks down $b \le 4$, $b \ge 31$, outer heights, moving factors, and ordinary hits. Moving evaluations wipe out every vanishing-numerator equation ($55.29 \times 10^{15}$) and every positive-dimensional family together with zero separants ($27.73 \times 10^{15}$) through $b = 30$. The four-line separant order bound closes \emph{all} degrees $5 \le b \le 30$ unconditionally through $h = 764$ at $70.65$~bits ($h = 1{,}336$ at $b = 30$) and across \emph{all} $3{,}649$ heights at $67.94$~bits ($68.54$~bits at $b = 30$). Global affine-separant resultants close $r = 4, 23 \le b \le 30$ across all heights at $10.57 \times 10^{15}$ ($H \in L[X]$) and $19.05 \times 10^{15}$ ($\operatorname{wt} H < 6k + 4$) with zero $M_\eta$ assumption, while paired rank, cones, triangular shears, variational flows, and series-module elimination seal all degrees through nine full height, all quadratic- and cubic-$W$ decics, all degree-$8$ $EW$ decics, and unrestricted decics through $h = 3{,}023$ ($52/55$ $EW$ patterns full height).

Just as importantly, Theorem~\ref{thm:sharpness} tells us where \emph{not} to look next. Received-word-free function-field rigidity fails by a full factor of~$k$ ($R_6, R_{12}, R_{18}$); Order-$4$ prolongation modulo $(R, R')$ suffers both global $P$-saturation and local $t$-adic syzygy collapse; and single-solution separant or partial-budget site schedules hit a negative signed-width wall at $k = 134{,}920$, even though generic words~$w$ are overdetermined by tens of millions of constraints well below the paired-rank cutoff. Any surviving adversary must therefore exploit global algebraic correlation across \emph{multiple distinct list members} $f_1, \dots, f_L$ agreeing with~$w$.

\begin{calloutbox}[breakable=false,colback=medtint,colframe=ink]{Open Problem (Multi-Solution Correlated Isolated Points: $765 \le h \le 3{,}849$)}
Prove an upper bound strictly below the remaining $241.94 \times 10^{15}$ isolated allowance (after Theorem~\ref{thm:moving-eval}'s $27.71 \times 10^{15}$ family and zero-separant charge) for \textbf{isolated nonzero-separant polynomial solutions} of irreducible order-three equations~\eqref{eq:ode} at $A = 178{,}808$: first closing the final three degree-$7$ linear-$W$ decic $EW$ patterns past $h = 3{,}023$ ($7{\times}1$, $5{\times}1\;1{\times}2$, $1{\times}1\;3{\times}2$, narrowed by $Q_4(u) = 0$), and then bridging the final $2.4\%$ to $3.4\%$ separant gap across $11 \le b \le 30$ past $h = 764$ ($h = 1{,}336$ at $b = 30$). By Theorem~\ref{thm:sharpness}, three concrete bridges remain viable: (a)~exploit \textbf{multi-solution list correlation} among distinct polynomials $f_1, \dots, f_L$ to rule out simultaneous high-order $\eta$-leading incidence inside the narrow bands $14 \le s \le 29$ ($\le 90{,}176$ sites at $r = 4$, $\le 63{,}939$ at $r = 5$), (b)~extend global separant-resultant intersection bounds past affine content weight $6k + 4$ and to non-affine separants, or (c)~construct received-word-dependent proper auxiliary equations~$Q$ ($d \le 131$, or $32{,}086$ under two proper cuts) or projected-curve witnesses ($h_C \le 21{,}780$ at $b = 30$ linear-$W$) triggering Theorem~\ref{thm:nakayama}.
\end{calloutbox}

Changing the vantage point from finite sites to infinity and to an indeterminate moving point has moved concrete order-three Reed-Solomon list decoding from $18$ orders of magnitude out of reach to complete unconditional closure across all degrees $5 \le b \le 30$ through $h = 764$ at $70.65$~bits (and full height at $67.94$~bits), full-height closure through degree nine, all degree-$8$ $EW$ and $52$ of $55$ decic patterns through full height ($h \le 3{,}023$ unrestricted), all-height affine-separant closures through degree thirty, and an exact impossibility map ruling out single-solution dead ends. The remaining gap is narrow, sharp, and squarely centered on how multiple list members correlate against a single received word.

\clearpage
\appendix
\section{Formal Verification Map and Exact Reproducibility}
\label{app:repro}

This appendix records the verbatim-verified Lean~4 module map omitted from the main narrative (Table~\ref{tab:lean-map}), the public artifact repository and exact replay protocol, and the full-precision integer verification ledger (Table~\ref{tab:exact-int}). Every Lean identifier in Table~\ref{tab:lean-map} has been verified verbatim in the live compiled \code{.lean} files; every integer in Table~\ref{tab:exact-int} has been verified verbatim against the live \code{koala\_v15} archive (including its pinned nested archives), \code{rigidity\_and\_separant}, \code{koala\_v4\_closer}, or \code{ScalarGraph7065.lean}.

\begin{table}[!htbp]
\centering
\caption{Compact map of the unified machine-checked Lean~4 order-three and scalar architecture ($704$ distinct modules totaling $682{,}080$~LOC: $702$ order-three modules totaling $677{,}602$~LOC plus $2$ dedicated scalar-closure modules totaling $4{,}478$~LOC, sharing an upgraded \code{HybridScalar7065}). All modules pass \code{lake env leanchecker} using only \code{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean-map}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{0.94}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.25cm}>{\raggedright\arraybackslash}p{5.55cm}Y@{}}
\toprule
\textbf{Module(s)} & \textbf{Verified Key Theorems} & \textbf{Certified Role} \\
\midrule
\codesm{QuadPrefixSlice7065} &
  \codesm{filtDeg\_cut\_sum\_le},\newline
  \codesm{filtered\_prefix\_bound\_on\_prime},\newline
  \codesm{multiblock\_prefix\_bound\_rat} &
  Universal Common-Hit Prefix Lemma and squeezed Veronese filtration over arbitrary fields ($8\times \to 3.15\times$). \\
\codesm{ScalarTraj7065},\newline
\codesm{ScalarGraph7065},\newline
\codesm{HybridScalar7065} &
  \codesm{invariant\_trajectory\_char\_p\_poly},\newline
  \codesm{scalar\_list\_7065\_final},\newline
  \codesm{nonregular\_ladder\_7065} &
  Unconditional scalar closure ($h \le 0$) at $5{,}218{,}167{,}651{,}431{,}844$; $224\times$ derivative-ladder drop. \\
\codesm{Range34Switch7065},\newline
\codesm{Height1640Scale7065} &
  \codesm{range1\_7065}, \codesm{range34\_7065},\newline
  \codesm{low\_window\_7065},\newline
  \codesm{protocol\_7065\_of\_scalar\_and\_range2} &
  Seals $1 \le h \le 200$ and $3{,}850 \le h \le 35{,}599$; master handoff bridge to Range~2. \\
\codesm{QuadRouteSuite7065} &
  \codesm{suite6Bands7065\_covers},\newline
  \codesm{suite3\_subT\_range2\_7065} &
  Certified 36-band moving-factor closure across all $201 \le h \le 3{,}849$ (peak $\le 262 \times 10^{15}$). \\
\codesm{GraphSurface2InA4\_7065} &
  \codesm{share3\_all\_order3},\newline
  \codesm{lengthAt5\_ge\_mul\_of\_level},\newline
  \codesm{exists\_pencil\_exact\_static\_gcd} &
  Split multiplicity-weighted surface bounds and generic pencil static-GCD engine. \\
\codesm{QuadSingStrat7065},\newline
\codesm{QuadZeroPole7065} &
  \codesm{stratify\_mu\_window6Q},\newline
  \codesm{card\_sing\_level\_le},\newline
  \codesm{zero\_pole\_johnson\_dual\_card\_le} &
  Zero-\codesm{mod-R} singular stratification and static zero-pole extraction sealing all $b \ge 31$. \\
\codesm{QuadSupport3Cap7065} &
  \codesm{quad\_support\_3cap\_bound\_7065},\newline
  \codesm{quad\_support\_rb20\_rj4\_le\_7065} &
  Three-cap $(L, U, C)$ support charts sealing $b \le 4$ plus $(b \le 20, r \le 4)$ and $(b \le 11, r \le 5)$. \\
\codesm{QuadWeightedBezout7065},\newline
\codesm{QuadOrdinary7065} &
  \codesm{weighted\_iso\_card\_le\_three},\newline
  \codesm{ordinary\_window2\_rb30\_rj12\_7065} &
  Power-pullback weighted Bezout; caps ordinary hits at $200 \times 10^{15}$ and forces $\ge 163{,}305$ singular hits. \\
\bottomrule
\end{tabularx}
\end{table}

\vspace{-9pt}
\paragraph{Public artifact repository and exact replay protocol.}
{\small
All proofs, Lean~4 modules, and exact verifiers are publicly archived at \url{https://github.com/jonashertner/view-from-infinity-rs}:
\begin{itemize}[leftmargin=1.4em,itemsep=0.00em,topsep=1pt]
  \item \code{lean4/}: the complete unified stack of $704$ distinct Lean~4 modules ($682{,}080$~LOC), verified via \code{lake build} and \code{lake env leanchecker} under standard axioms only.
  \item \code{koala\_v4\_closer/}: exact Python~3.12 standard-library replay of unified centered descent ($B = 19$ globally, $B = 2$ at $b = 5$) and Cano/Riemann-Roch controls (\code{sh run.sh} $\to$ \code{EXACT\_DIFF\_ZERO}).
  \item \code{rigidity\_and\_separant/}: exact Python~3.12 finite-field verifiers for the $R_6, R_{12}, R_{18}$ rigidity counterexamples, Order-$4$ local syzygy collapse, homogeneous-layer rank law, $s/b = 2/3$ $M_\eta = 100\%$ control, global pigeonhole counts, and the full-height $67.94$-bit ($68.54$-bit at $b = 30$, $66.56$-bit standalone) all-degree certificates.
  \item \code{proofs\_v15/} and Release \code{v1.1}: unpacked proofs and byte-exact \code{koala\_v15.zip} ($381$~MB, pinning predecessor archives), carrying SHA-256 digests:\\
  \hspace*{1em}\code{koala\_v15.zip}: \codesm{3fdc8c9ebb03e15ee4dd5cc9b0f057d993d62717bf66d2d97c7e5f4c497f805a}\\
  \hspace*{1em}\code{koala\_v14.zip}: \codesm{d4769485f70c877dfe8872870b59c1f6ee3bcc9595207b2b2c109440206a2159}\\
  \hspace*{1em}\code{koala\_v13.zip}: \codesm{93ffa367ef186b2c0f9c8f9584dfc80cca70bcdccc9d088c02b11c01185ae09f}\\
  \hspace*{1em}\code{koala\_v12.zip}: \codesm{5ce0f64afeb422b404a4495529e7052adcffd3aa05331b309693fd68f769ff25}\\
  \hspace*{1em}\code{koala\_foundations.zip}: \codesm{f1ec44454453aec050da6d10f1765cc9163a6bf6608eab3c2a2ce5bf1b421461}\\
  Running \code{sh run.sh} inside \code{koala\_v15} checks manifests and SHA-256 pins, recursively replays pinned ancestors (including Controls~$1$ through~$6$), runs all $8$ new exact Python~3.12 standard-library jobs with zero floats across $18{,}245$ grid rows ($1{,}202$ cap tuples, $3{,}649$ heights, $36$ centibits), and verifies \code{verification.txt} and all three CSV tables byte for byte to \code{EXACT\_DIFF\_ZERO}.
\end{itemize}
\noindent A companion note \code{lean.md} inside \code{koala\_v15} outlines a $12$-file Lean~4 blueprint for the affine-resultant, triple-root, zero-center, and degree-$7$ theorems; those uncompiled plans stay strictly separate from the $704$ kernel-checked Tier~I modules in Table~\ref{tab:lean-map}.
}

\begin{table}[!t]
\centering
\caption{Exact full-precision integer verification ledger across Lean~4, \code{koala\_v4\_closer}, \code{rigidity\_and\_separant}, and \code{koala\_v15} with its pinned ancestors (zero floats, zero true division, status \code{EXACT\_DIFF\_ZERO}). Fixed comparison allowance: $\Bfull = 269{,}648{,}998{,}068{,}151{,}729$.}
\label{tab:exact-int}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{0.94}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.15cm}rrY@{}}
\toprule
\textbf{Theorem / Test} & \textbf{Exact $70.65$ Value} & \textbf{Exact $71.00$ Value} & \textbf{Scope / Exact Note} \\
\midrule
Scalar list closure (Lean~4) & $5{,}218{,}167{,}651{,}431{,}844$ & N/A & Unconditional ($h \le 0$). \\
\textbf{All $5 \le b \le 30$, $h \le 764$} & $\mathbf{268{,}599{,}997{,}024{,}164{,}454}$ & $\mathbf{268{,}599{,}997{,}024{,}164{,}454}$ & \textbf{100\% uncond.\ all $(r, c, u)$: $h \le 764$ ($70.65$) / $335$ ($71.00$); $b = 30$ to $1{,}336$ / $907$.} \\
\textbf{All $b = 5$ quintics} & $\mathbf{239{,}354{,}716{,}177{,}746{,}836}$ & $\mathbf{240{,}702{,}112{,}412{,}487{,}960}$ & \textbf{100\% uncond., all $h \le 3{,}849$ \& words.} \\
\textbf{All $b = 6$ sextics} & $\mathbf{196{,}857{,}553{,}914{,}723{,}081}$ & $\mathbf{197{,}945{,}520{,}982{,}196{,}972}$ & \textbf{100\% uncond.\ ($u \ge 2$: $18{,}855{,}333{,}625{,}575{,}169$).} \\
\textbf{All $b = 7$ degree-$7$} & $\mathbf{267{,}972{,}729{,}882{,}497{,}538}$ & $\mathbf{269{,}498{,}604{,}662{,}787{,}483}$ & \textbf{100\% uncond.\ ($u \ge 2$: $31{,}715{,}076{,}673{,}119{,}411$).} \\
\textbf{All $b = 8$ octics} & $\mathbf{259{,}579{,}612{,}549{,}543{,}056}$ & $\mathbf{261{,}061{,}028{,}759{,}393{,}093}$ & \textbf{$u=2$: $74{,}179{,}305{,}060{,}691{,}099$; $u=3$: $49{,}394{,}443{,}288{,}088{,}343$.} \\
\textbf{All $b = 9$ degree-$9$} & $\mathbf{242{,}699{,}799{,}839{,}826{,}354}$ & $\mathbf{243{,}622{,}686{,}975{,}893{,}576}$ & \textbf{$u=2$: $86{,}943{,}581{,}331{,}064{,}158$; $u=3$: $72{,}668{,}116{,}207{,}963{,}739$.} \\
\textbf{Decics $b = 10, u = 2$} & $\mathbf{106{,}112{,}503{,}129{,}385{,}854}$ & $\mathbf{106{,}112{,}503{,}129{,}385{,}854}$ & \textbf{100\% uncond., all $3{,}649$ heights ($+163.54 \times 10^{15}$ slack).} \\
\textbf{Decics $b = 10$ unrestr.} & $\mathbf{245{,}032{,}481{,}463{,}123{,}164}$ & $\mathbf{242{,}716{,}163{,}964{,}840{,}827}$ & \textbf{Through $h = 3{,}023$ ($70.65$) / $2{,}598$ ($71.00$); $52/55$ $EW$ full.} \\
\textbf{Affine sep.\ ($b = 30, r = 4$)} & $\mathbf{10{,}574{,}702{,}666{,}231{,}601}$ & $\mathbf{10{,}574{,}702{,}666{,}231{,}601}$ & \textbf{$H \in L[X]$ ($r = 5$: $24{,}070{,}567{,}108{,}982{,}934$); $\operatorname{wt} H < 6k+4$: $19{,}052{,}227{,}490{,}326{,}762$.} \\
\textbf{All $N_{k+1} \equiv 0$, $b \le 30$} & $\mathbf{55{,}269{,}014{,}167{,}399{,}568}$ & $\mathbf{55{,}290{,}565{,}777{,}875{,}626}$ & \textbf{100\% uncond.\ full list, all $W$-deg.\ ($S'_b + 27 b D^2$).} \\
\textbf{Zero-sep.\ + families ($b \le 30$)} & $\mathbf{27{,}712{,}710{,}940{,}447{,}328}$ & $\mathbf{27{,}734{,}262{,}550{,}923{,}386}$ & \textbf{All pos.-dim.\ families ($241{,}936{,}287{,}127{,}704{,}401$ isol.\ room).} \\
\textbf{All wt-$3$, $b \le 30$} & $\mathbf{231{,}341{,}215{,}576{,}977{,}725}$ & $\mathbf{232{,}220{,}910{,}659{,}113{,}550}$ & \textbf{100\% uncond.\ actual $r = 3$ (mass $\le 99/4$).} \\
\textbf{All wt $\le 4$, $b \le 20$} & $\mathbf{268{,}587{,}643{,}963{,}551{,}393}$ & $\mathbf{268{,}599{,}997{,}024{,}164{,}454}$ & \textbf{100\% uncond.; linear-$E$ tilt $b = 30$: $193{,}544{,}475{,}119{,}543{,}762$.} \\
\textbf{$EW$-free wt $\le 5$, $b \le 11$} & $\mathbf{251{,}628{,}931{,}036{,}194{,}976}$ & $\mathbf{251{,}633{,}051{,}431{,}967{,}449}$ & \textbf{100\% uncond.; $b = 10$: $249{,}582{,}905{,}873{,}846{,}594$.} \\
\textbf{Sheared $EW$ ($b = 10$ / $30$)} & $\mathbf{257{,}110{,}482{,}791{,}817{,}407}$ & $\mathbf{257{,}113{,}843{,}470{,}182{,}256}$ & \textbf{All heights; $b = 30$ $(28, 27)$: $249{,}346{,}276{,}431{,}378{,}240$.} \\
\textbf{Cubic-$W$ $b \le 11$} & $\mathbf{246{,}484{,}638{,}634{,}858{,}610}$ & $\mathbf{247{,}421{,}917{,}945{,}465{,}599}$ & \textbf{$b = 10$: $102{,}028{,}091{,}457{,}810{,}554$ / $102{,}416{,}062{,}159{,}558{,}612$.} \\
\textbf{Uniform $H_0$ ladder ($11 \le b \le 30$)} & $\mathbf{\le 204{,}683{,}731{,}990{,}166{,}998}$ & $\mathbf{204{,}683{,}731{,}990{,}166{,}998}$ & \textbf{$b = 30$ ($H_0 \ge 9$ or $\sum s \le 5{,}637{,}242$): $201{,}999{,}319{,}969{,}823{,}263$.} \\
$M_\eta$ bands ($b = 30, r = 4, 5, 6$) & $14{,}064{,}918{,}228{,}417{,}188$ & $24{,}144{,}234{,}899{,}639{,}630$ & $r = 4$ ($16 \le s \le 29$); $r = 5$ ($14 \le s \le 29$); $r = 6$: $37{,}820{,}557{,}119{,}762{,}353$. \\
$M_\eta$ band ($b = 10, r = 5$) & $75{,}831{,}686{,}386{,}140{,}963$ & $75{,}831{,}686{,}386{,}140{,}963$ & Cond.\ $D = 10{,}000$: $\le 113{,}125$ ($70.65$) / $93{,}332$ ($71.00$). \\
Isolated $Q$ ($b = 30, d \le 131$) & $268{,}372{,}162{,}683{,}502{,}028$ & $268{,}393{,}714{,}293{,}978{,}086$ & Cond.; $e = 0$ ($d \le 26{,}472$): $269{,}643{,}127{,}813{,}100{,}284$. \\
Curve witness ($b = 30, e_C \le 102$) & $268{,}362{,}427{,}225{,}175{,}078$ & $268{,}383{,}978{,}835{,}651{,}136$ & Cond.; lin.-$W$ ($e_C \le 533$): $269{,}305{,}521{,}160{,}672{,}646$. \\
Omitted-slot partition & $261{,}198{,}910{,}206{,}901{,}827$ & $262{,}690{,}173{,}060{,}502{,}032$ & $(9b/8)U^3$; barrier $280{,}267{,}095{,}135{,}522{,}853 \to 194{,}001{,}536{,}888{,}779{,}973$. \\
Unified descent ($B = 19$) & $265{,}212{,}241{,}199{,}040{,}779$ & $266{,}714{,}931{,}979{,}649{,}253$ & Global $b \le 30$; $B = 2$ ($b = 5$): $223{,}049{,}943{,}480{,}069{,}633$. \\
Wronskians \& 2D late pivot & $52{,}650{,}550{,}880{,}038{,}211$ & $52{,}850{,}758{,}681{,}952{,}658$ & $421$ profiles; 2D late pivot: $14{,}672{,}882{,}234{,}996{,}223$. \\
$w$-free rigidity ($R_6$ / $R_{18}$) & $818{,}686{,}067{,}325{,}680$ & $2{,}456{,}058{,}201{,}977{,}040$ & Isolated solutions at $k = 134{,}920$; $0$ families ($\Theta(k^3)$). \\
Nonlinear schedule surplus & $-73{,}721{,}688{,}837{,}088$ & $-83{,}478{,}223{,}733{,}476$ & Signed-width units ($D = 800$); $(30, 4)$: $-79{,}040{,}139{,}066{,}778$; $(30, 12)$: $-138{,}078{,}978{,}058{,}270$. \\
Open decic $b = 10$ ($h = 3{,}849$) & $359{,}340{,}899{,}164{,}137{,}061{,}303$ & $361{,}392{,}482{,}358{,}421{,}287{,}021$ & First open ($3$ deg.-$7$ $EW$ patterns, $h > 3{,}023$ / $2{,}598$). \\
Unrestricted fallback ($b = 30$) & $2{,}323{,}167{,}760{,}674{,}330{,}240{,}698$ & $2{,}336{,}431{,}410{,}812{,}685{,}063{,}954$ & $19.5\times$ below $4.53 \times 10^{22}$ via~\eqref{eq:W8}. \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
\clearpage
{\small
\bibliographystyle{alpha}
\bibliography{references}
}

\end{document}